%% file: main.tex
\documentclass[11pt,a4paper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=23pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.90]{helvet}

\usepackage{microtype,booktabs,array,enumitem,xcolor,fancyhdr,needspace}
\usepackage{titlesec}
\definecolor{ink}{HTML}{17304A}
\definecolor{accent}{HTML}{006659}
\definecolor{quiet}{HTML}{455C70}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Elliptic Curve Discrete Logarithms in L[1/2] Time},
 pdfauthor={Kaiyi Zhang},pdfsubject={Discrete logarithms on elliptic curves over explicit finite fields},
 pdfkeywords={elliptic curves, elliptic nets, discrete logarithms, theta functions, lattice Gaussian sums}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{open,openlevel=1}
\titleformat{\section}{\large\bfseries\sffamily\color{ink}}{\color{accent}\thesection}{.72em}{}
\titleformat{\subsection}{\normalsize\bfseries\sffamily\color{accent}}{\thesubsection}{.7em}{}
\titlespacing{\section}{0pt}{2.2ex plus .4ex minus .3ex}{.8ex}
\titlespacing{\subsection}{0pt}{1.55ex plus .35ex minus .25ex}{.65ex}
\setlist{nosep,topsep=3.5pt,leftmargin=1.65em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\allowdisplaybreaks[1]
\renewcommand{\headrulewidth}{.38pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{quiet!48}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{opening}{\fancyhf{}\renewcommand{\headrule}{}\fancyfoot[C]{\small\sffamily\color{quiet}\thepage}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathbb N}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}

\newcommand{\HH}{\mathcal H}
\newcommand{\cA}{\mathcal A}

\newcommand{\cD}{\mathcal D}
\newcommand{\cT}{\mathcal T}
\newcommand{\cS}{\mathcal S}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\val}{\operatorname{val}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SM}{D_*}
\newcommand{\code}[1]{\textnormal{\texttt{\small #1}}}
\newcommand{\scale}{\sqrt{\ln q\,\ln\ln q}}
\newcommand{\tagref}{\href{https://github.com/kzoacn/math/releases/tag/ec-dlog-lean-v1}{\code{ec-dlog-lean-v1}}}
\newcommand{\formalurl}[2]{\href{https://github.com/kzoacn/math/blob/ec-dlog-lean-v1/lean/ec-dlog-lean/certified/ECSolve/#1.lean}{\code{#2}}}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\head}[1]{\par\smallskip\noindent{\sffamily\bfseries\color{ink}#1.}\enspace}
\newcommand{\Th}{\Theta}

\newcommand{\norm}[1]{\lVert#1\rVert}
\title{Elliptic Curve Discrete Logarithms in~$L[1/2]$~Time}
\author{Kaiyi Zhang}
\newcommand{\affiliation}{Tsinghua University}
\date{16 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
\thispagestyle{opening}
\noindent{\small\sffamily\bfseries\color{accent}RESEARCH PREPRINT}\hfill{\small\sffamily\color{quiet}\@date}\par
\vspace{.9em}
\noindent\parbox[t]{\linewidth}{\raggedright\sffamily\fontsize{22.6pt}{26.8pt}\selectfont\bfseries\color{ink}\@title}\par
\vspace{.68em}
\noindent{\large\@author}\par
\noindent{\normalsize\color{quiet}\affiliation}\par
\vspace{.25em}\noindent\textcolor{accent}{\rule{\linewidth}{.7pt}}\par}
\makeatother
\renewenvironment{abstract}{\smallskip\noindent\begin{minipage}{\linewidth}\small\setlength{\parskip}{3pt}\textbf{Abstract.}\enspace}{\end{minipage}\par\medskip}
\begin{document}
\maketitle
\input{abstract}
\input{introduction}
\input{formal}
\input{nets}
\input{search}
\input{tate}
\input{shells}
\input{lifting}
\input{arithmetic}
\input{windows}
\input{cost}
\clearpage
\appendix
\linespread{1.012}\selectfont
\input{gaussian}
\input{references}

\end{document}

%% file: abstract.tex
\begin{abstract}
We present a deterministic classical algorithm for computing discrete logarithms on arbitrary elliptic curves over finite fields $\mathbb{F}_q$. The algorithm runs in worst-case time
\[
L_q[1/2,\sqrt{12}]
=\exp\!\left((\sqrt{12}+o(1))\sqrt{\ln q\,\ln\ln q}\right).
\]
To the best of our knowledge, this is the first publicly described classical approach to achieve an $L[1/2]$ time bound for the general elliptic curve discrete logarithm problem.

Our approach reduces the search for a discrete logarithm to the evaluation of weighted sums. Given two points $P$ and $Q$, we use elliptic nets to construct a weight that is nonzero precisely when $[x]P=Q$. By representing candidate logarithms as digit vectors and summing over spheres, we can isolate individual solutions and recover their digits successively. The key to evaluating these sums efficiently is a connection between elliptic nets, theta functions and Gaussian sums over lattices.

We also give an independent formal proof in Lean~4 that a different deterministic algorithm solves the same problem in worst-case time $L_q[1/2,c]$ for some absolute constant $c>0$.
\end{abstract}

%% file: introduction.tex
\section{The question and the two bounds}\label{sec:introduction}

Let $p$ be a prime and $f$ a monic irreducible polynomial of degree $m$ over $\F_p$.
The field $k=\F_p[t_0]/(f)$ of size $q=p^m$ is given in its power basis. We allow all nonsingular long Weierstrass equations
\begin{equation}\label{eq:curve}
 E:\quad y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6
\end{equation}
over $k$, with identity $O$. Given $P,Q\in E(k)$, the requested output is the least $i\ge0$ with $[i]P=Q$, or a separate word for absence. A second output format includes $\ord(P)$ even on failure. No order, factorization or membership promise is supplied. All integers are in binary. Write
\[
 n=3+\lceil\log_2 q\rceil,\qquad X_n=\sqrt{n\log_2 n},\qquad
 L_q[1/2,c]=\exp\big((c+o(1))\scale\big).
\]
Thus an upper bound with constant $c$ means $\log_2 T\le(c+o(1))X_n$ as $q\to\infty$, uniformly on valid inputs.

\begin{theorem}[Machine-checked existence, {\cite{verified}}]\label{thm:formal}
For some fixed real $c>0$, a fixed deterministic single-tape machine solves the problem in worst-case bit time bounded by $L_q[1/2,c]$. The version returning the order as well has such a bound, possibly with a different constant.
\end{theorem}

\begin{theorem}[Explicit bound by mathematical analysis]\label{theorem:search}
For each of the two output formats there is a fixed deterministic single-tape machine whose worst-case bit time is bounded by $L_q[1/2,\sqrt{12}]$.
\end{theorem}

The two theorems have the same input and output conventions. Section~\ref{sec:formal} identifies the archived proof of Theorem~\ref{thm:formal}. We give an independent argument for Theorem~\ref{theorem:search} in Sections~\ref{sec:nets}--\ref{sec:cost} and Appendix~\ref{app:gaussian}. This primarily AI-generated work awaits human review. Neither time bound predicts a practical crossover.

\subsection{Where the leading constant comes from}

Arrange about $\sqrt n$ small digits into $d$ groups of equal capacity. Write $Y$ for the radix of a whole group. The integer choices in \eqref{eq:parameters} give
\begin{equation}\label{eq:scalesintro}
 d\sim\sqrt{12}\sqrt{n/\log_2 n},\qquad
 \log_2 Y=(1/\sqrt{12}+o(1))X_n.
\end{equation}
Write $\SM$ for a factor of the form $2^{O(\sqrt n)}$ in an upper bound. Fixed products and fixed powers of such factors still have this form. Their logarithms are $o(X_n)$.

The key distinction for a single head is how far it needs to move during each part of the calculation. We store dense coefficient arrays on the right of an origin marker. To evaluate the sum at one interpolation node, we first evaluate the fixed series there. Their values, together with short descriptions of the exponents and constraints, fit on the left. The head stays on that side throughout the numerical sum, then brings one ring element back to the marker.

\begin{center}\small
\begin{tabular}{@{}p{.40\linewidth}lll@{}}
\toprule
Stage & Count & Cost per item & Total\\
\midrule
Operations with array access & $Y^8$ & $Y^2$ & $Y^{10}$\\
Local node evaluations & $Y^2$ & $Y^4 n^{d/2}$ & $Y^6 n^{d/2}$\\
\bottomrule
\end{tabular}
\end{center}
All entries suppress factors $\SM$. A node uses at most $\SM Y^4$ frequency tuples. Each tuple entails at most $d$ interval restrictions and can be handled in $\SM n^{d/2}$ steps. The two rows account for different runs of the head, so we add their costs. In units of $X_n$ the normalized logarithmic bound is
\[
        \max\left\{\frac{10}{\sqrt{12}},
            \frac6{\sqrt{12}}+\frac{\sqrt{12}}2\right\}=\sqrt{12}.
\]
Section~\ref{sec:cost} proves that the numerical calculation never needs to retrieve an array coefficient after a node has been prepared.

\subsection{How the sum identifies an integer}

An elliptic net vanishes on relations among points. A polynomial quotient, evaluated even where both original terms vanish, produces a weight with the opposite support. A sum of weights could vanish by cancellation. By varying the center and the squared length of a digit vector, we arrange that a solution contributes alone to at least one sum. Once a sum is nonzero, fixing one digit at a time recovers a witness.

The remaining difficulty is evaluating a sum whose individual terms need not be enumerated. We deform all points together to a nodal curve. Theta expansions on this family have quadratic exponents and signed inequalities. A signed difference for each of at most $d$ quotients leaves just one interval per quotient after expansion. A rational identity replaces many coordinate restrictions by a single quadratic test at each digit level. Simultaneous approximation of the remaining intervals uses a lattice Gaussian algorithm whose dependence on dimension $s$ is $2^{O(s)}$.

\subsection{Relation to earlier work}

We use $L[1/2]$ as shorthand for $L_q[1/2,c]$ with an absolute constant $c>0$. For $b=\lceil\log_2 q\rceil$, this means a bound of $2^{O(\sqrt{b\log b})}$. The claim in the abstract concerns a uniform worst-case bound over all elliptic curves and all explicitly presented finite fields.

\Needspace{5\baselineskip}
\head{Field restrictions and heuristics}
Diem~\cite[Theorem~2]{diem} proved an expected-time bound that is subexponential for certain families of extension fields. For binary fields $\F_{2^b}$, Semaev~\cite{semaevbinary} gave a heuristic estimate of $2^{O(\sqrt{b\log b})}$ based on summation polynomials and a first fall degree assumption. Theorem~\ref{theorem:search} requires no such assumption.

\head{Prime fields}
Let $q=p>3$ be prime and suppose $Q\in\langle P\rangle$. Given the order of $P$, Akshima et al.~\cite[Corollary~2]{akshima} give an expected time bound of $2^{O(b/(\log b)^{1/4})}$. For each fixed integer $h\ge2$, Kaarelson~\cite[Theorem~1]{kaarelson} obtains expected time $p^{2/h+o(1)}$ as $p$ grows. Under a tensor contraction assumption, Liu, Zhang and Ren~\cite[Theorem~1.1]{lzr} give a deterministic bound of $2^{O(b/\sqrt{\log\log b})}$ for prime-order curves. Saroha~\cite{saroha} extends that result to arbitrary curves over prime fields and includes a membership test under the same assumption. The bounds above do not give the $L[1/2]$ rate.

\head{Coordinates and elliptic nets}
The algorithm uses the coordinates of points throughout, so Shoup's lower bound for generic group algorithms~\cite[Theorem~1]{shoup} does not apply. Lauter and Stange~\cite[Theorem~1]{lauter} related elliptic curve discrete logarithms in odd characteristic to problems about elliptic divisibility sequences. We use Stange's elliptic nets~\cite{stange} to construct weights supported on solutions, then sum the weights over spheres. The quadratic summation method grew out of earlier work on multiplicative groups of finite fields~\cite{zhang}.

\head{Earlier versions}
Our preprint of 15 December 2026~\cite{earlier} introduced the sphere and theta approach and proposed the same leading constant on multiple tapes with a smaller space bound. Here we use rational residue weights in every characteristic and count the movements of a single head. We retain dense arrays, allowing $\SM Y^2$ bits of space. The separate Lean proof~\cite{verified} uses a different search procedure.

%% file: formal.tex
\section{The common specification and the archived proof}\label{sec:formal}

\subsection{From a word to a mathematical problem}

The specification in \formalurl{Specification}{Specification.lean} is independent of the evaluator. A natural number has its binary digits in increasing order of significance, with digit $\beta$ written as $1\beta$. Append $00$. The number zero has no preceding digits. A pair has the tag $01$ followed by the two words. Tuples associate to the right and lists end with number zero. These rules give a unique parse by recursion.

Write residues in $[0,p)$, polynomials in ascending coefficient order and field elements with exactly $m$ coefficients. The list for $f$ includes its leading $1$. Use the number zero for $O$ and a coordinate pair for a finite point. The input is
\[
             ((p,f),\,(a_1,a_2,a_3,a_4,a_6),\,P,\,Q).
\]
Its length is $O(n)$ since $m(1+\log p)=O(n)$. Primality, irreducibility, nonsingularity and incidence are promises. No behaviour is specified on malformed words. The problem uses explicit coordinates throughout.

The failure word is $00$. A successful value $i$ is the pair of numbers $(i,0)$, so $i=0$ gives $010000$. For a joint answer pair the order with the answer word. The head starts over the first input symbol in state zero and halts over the first output symbol with all other work erased. The tape is two-sided. Its blank and the symbols for bits zero and one have distinct codes $0,1,2$. The machine has a fixed finite alphabet and finite control.

In \code{SearchAt}$(c)$ the machine and a clock $t:\N\to\N$ are chosen before the valid input. The machine halts in at most $t(q)$ transitions and returns the specified answer. The clock satisfies
\[
 \frac{\ln t(q)}{\scale}\longrightarrow c,\qquad
 t(q)\le \exp\big((c+\epsilon)\scale\big)
 \quad\text{eventually for every }\epsilon>0 .
\]
The predicate \code{OrderAndSearchAt} uses the same quantifiers and requires the order even if the logarithm is absent. The limit concerns the upper bound. The running time on a particular input can be smaller.

\subsection{What was checked}

\begin{proof}[Proof of Theorem~\ref{thm:formal}]
In the versioned archive~\cite{verified}, the following declarations in the namespace \code{ECSolve} are proved in \formalurl{Verification}{Verification.lean}.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Declaration & Proposition, with namespace omitted\\
\midrule
\code{elliptic\_discrete\_logarithm} & $\exists c\in\R,\quad 0<c\ \wedge\ \code{SearchAt}(c)$\\
\code{order\_and\_logarithm} & $\exists c\in\R,\quad 0<c\ \wedge\ \code{OrderAndSearchAt}(c)$\\
\bottomrule
\end{tabular}
\end{center}
The definition of correctness quantifies over every natural solution, so in the success case the returned integer is the least one. In the other case it proves nonexistence. The predicate for a pair also specifies the least positive period. Thus the two propositions give the stated conclusions.

To locate the main dependencies, \formalurl{Algorithm}{Algorithm.lean} proves correctness of the algorithm from an annihilator, primary decomposition and weighted prefix searches. The simultaneous reconstruction and the implementation of the numerical solver in \formalurl{Gauss}{Gauss.lean} discharge the prefix-cost premise of \formalurl{AlgorithmBits}{AlgorithmBits.lean}. The machine compiler accounts for bit operations and single-tape simulation. There is no unimplemented summation oracle in the two declarations above.
\end{proof}

The \tagref{} archive uses Lean 4.30.0-rc2. Its main build checks 508 local modules. The build with optional parameter results checks 522. The declaration audit allows only propositional extensionality, classical choice and the quotient axiom. Nanoda and con-leche also accepted the exported proofs of the search theorem and its expanded single-tape statement. The \href{https://github.com/kzoacn/math/tree/ec-dlog-lean-v1/lean/ec-dlog-lean/checks}{external checks} specify the two roots and their dependencies.

\head{Separation of the arguments}
The following construction uses spheres in place of the prefix queries, and a different lattice sum routine. We do not assign a numerical value to the exponent of the archived compiler. Theorem~\ref{theorem:search} will follow by counting the operations and tape movements of the construction itself.

%% file: nets.tex
\section{An elliptic net supported on solutions}\label{sec:nets}

\subsection{A regular model for the net}

Write $L(x)=a_1x+a_3$ and $N(x)=x^3+a_2x^2+a_4x+a_6$. Use affine points $R_j=(x_j,y_j)$, $1\le j\le s$, with distinct $x_j$ and $Z_j=2y_j+L(x_j)\ne0$. The notation $R_v=\sum_j[v_j]R_j$ is reserved for integer vectors $v$. For standard basis vectors $e_j$, set
\[
 A_j(v)=2v_j^2-v_j\sum_i v_i,\quad B_{ij}(v)=v_iv_j,\quad
 D_v=\sum_j A_j(v)+\sum_{i<j} B_{ij}(v).
\]
Following the net convention of~\cite{stange}, we fix the normalization of $W_v$ by the complex formula
\begin{equation}\label{eq:sigma}
 W_v=\frac{\sigma(\sum_j v_jz_j)}
 {\prod_j\sigma(z_j)^{A_j(v)}
  \prod_{i<j}\sigma(z_i+z_j)^{B_{ij}(v)}} .
\end{equation}
Here $\sigma(z)=z+O(z^5)$, $x=\wp-(a_1^2+4a_2)/12$ and $2y+L(x)=-\wp'$. Thus $W_0=0$, $W_{-v}=-W_v$, $W_{e_i}=W_{e_i+e_j}=1$ for $i\ne j$, and $W_{2e_i}=Z_i$. We spell out the algebraic meaning of \eqref{eq:sigma} since the characteristic can divide an index.

Over $\Z[a_1,a_2,a_3,a_4,a_6,x_1,\ldots,x_s]$ adjoin $y_j$ subject to $y_j^2+L(x_j)y_j=N(x_j)$. Denote this ring by $\cA$. It is free on the squarefree monomials in the $y_j$. It embeds in its characteristic-zero generic fibre, a domain by geometric integrality of the product of the generic curves. Put
\[
 E_j=Z_j^2=L(x_j)^2+4N(x_j),\qquad
 D=\prod_j E_j\prod_{i<j}(x_j-x_i).
\]
Use weights one for all base indeterminates and two for $y_j$. Reduction in the free basis never increases weighted degree.

\begin{lemma}\label{lemma:net}
If $\|v\|_1\le H$ for an integer $H\ge1$, then $D^{H^2}W_v\in\cA$ and its weighted degree is $O(s^2H^2)$. Under any specialization to the indicated open set of a smooth curve,
\[
                    W_v=0 \quad\Longleftrightarrow\quad R_v=O.
\]
\end{lemma}

\begin{proof}
For $v\ne0$ discard zero entries. Set $m_i=|v_i|$, $\epsilon_i=\operatorname{sgn}(v_i)$, $h_i=\binom{m_i}{2}$ and $u=\sum_i m_i$. Let $f_j$ be the usual ordered basis $1,x,y,x^2,xy,\ldots$ of $\mathcal L(u[O])$, with the first $u$ elements taken in order of pole. In particular, $x^i$ has pole order $2i$ and $x^iy$ has pole order $2i+3$. At $\epsilon_iR_i$ expand the ordinate as $\eta_i(w)$ in $w=x-x_i$. Form
\[
 \mathcal M_{(i,h),j}=[w^h] f_j(x_i+w,\eta_i(w)),
                     \qquad 0\le h<m_i ,
\]
with rows ordered first by $i$, then by $h$. The confluent formula in our convention is
\begin{equation}\label{eq:conf}
 W_v=(-1)^{\sum_i h_i}
 \prod_i\epsilon_i^{m_i u+\sum_{j>i}m_i m_j}
 \frac{\det\mathcal M\prod_i(-\epsilon_iZ_i)^{h_i}}
      {\prod_{i<j,\ \epsilon_i=\epsilon_j}(x_j-x_i)^{m_i m_j}} .
\end{equation}
Before confluence we use the Frobenius--Stickelberger determinant formula, in the basis above. For its derivative form see \^{O}nishi~\cite[equation~(0.1)]{onishi}. With complex parameters $w_i$ our normalization gives
\[
 \det(f_j(w_i))=
 \frac{\sigma(\sum_iw_i)\prod_{i<j}\sigma(w_i-w_j)}
      {\prod_i\sigma(w_i)^u}.
\]
Fix all but the last point in general position. Both sides are elliptic with pole order at most $u$ at $O$ and vanish at the first $u-1$ points. Riemann--Roch leaves a one-dimensional space. The leading term as the last point tends to $O$ reduces the scalar to that for $u-1$, starting from $1$. Let the $i$th cluster coalesce at $\epsilon_i z_i$. Divide by its Vandermonde in the increments, in increasing row order. The confluence on the left supplies $(-\epsilon_iZ_i)^{h_i}$, and the internal differences on the right supply $(-1)^{h_i}$. For pairs of equal signs use
$\sigma(z_i-z_j)\sigma(z_i+z_j)=(x_j-x_i)\sigma(z_i)^2\sigma(z_j)^2$.
Opposite signs give a signed sum argument. The sign from every pair of clusters is $\epsilon_i^{m_i m_j}$ and the point denominators contribute $\prod_i\epsilon_i^{m_i u}$. This proves \eqref{eq:conf}.

If $\eta_i=\sum b_h w^h$, then $b_0$ is $y_i$ or $-L(x_i)-y_i$, and
\[
 b_h=\frac{\epsilon_i Z_i}{E_i}\left([w^h]N(x_i+w)
       -a_1 b_{h-1}-\sum_{j=1}^{h-1}b_jb_{h-j}\right)\quad(h\ge1).
\]
Induction gives $E_i^{2h-1}b_h\in\cA$ of weighted degree at most $12h-2$ for $h\ge1$. In the induction the two positive indices in a product have combined denominator $E_i^{2h-2}$ before the final division. Multiplying row $(i,h)$ by $E_i^{2h}$ now gives entries of weighted degree at most $16u$. The total exponent used at $i$ is $m_i(m_i-1)$. Every remaining denominator exponent is at most $u^2$. The determinant, factors $Z_i^{h_i}$ and unused factors of $D^{H^2}$ have combined degree at most $24s^2H^2$.

This defines the same rational net in every characteristic. Singularity of the matrix is equivalent to a nonzero function in $\mathcal L(u[O])$ vanishing with the indicated multiplicities. The degree is exhausted. The divisor criterion on a genus-one curve is precisely $\sum_i [m_i]\epsilon_iR_i=O$. Coefficients of formal series, rather than divided derivatives, give this test also in characteristics two and three. For $v=0$ take the zero element directly.
\end{proof}

\subsection{Regularizing a multiplication quotient}

The addition identity for \eqref{eq:sigma}, in the form of Stange~\cite[Lemma~4.2]{stange}, gives
\begin{align}
 W_{u+v}W_{u-v}&=(x(R_v)-x(R_u))W_u^2W_v^2, \label{eq:polar}\\
 \sum_{\rm cyc} W_{u+v}W_{u-v} W_w^2&=0. \label{eq:ward}
\end{align}
The first line holds on the open set where $R_u,R_v$ are affine. This follows from the characteristic-zero identity on the smooth locus by regularity there. The second, summed cyclically over $(u,v,w)$, is a regular identity without coordinates of these sums. We may prove it in characteristic zero and specialize in $\cA[1/D]$. The same argument applies below after denominators have been removed.

Fix $e=e_1$. For odd $b>0$ write $\psi_b(x)=\sum_{j=0}^{l_b}c_j x^j$ for the division polynomial, with formal degree $l_b=(b^2-1)/2$ and leading coefficient $b$ before reduction. Set
\begin{equation}\label{eq:regular}
 X_v=x_1W_v^2-W_{v+e}W_{v-e},\qquad
 C_{b,v}=\sum_{j=0}^{l_b}c_j X_v^j (W_v^2)^{l_b-j}.
\end{equation}
If $W_v\ne0$, then $X_v=W_v^2 x(R_v)$ by \eqref{eq:polar}. At a zero it equals $-W_{v+e}W_{v-e}\ne0$ by Lemma~\ref{lemma:net}. In particular $X_0=1$. The division-polynomial identity and composition give
\begin{align}
 W_{bv}&=W_v C_{b,v},&
 C_{bc,v}&=C_{b,cv}C_{c,v}, \label{eq:composition}\\
 W_v=0&\ \Longrightarrow\ C_{b,v}=b X_v^{l_b}. \label{eq:hit}
\end{align}
For $v\ne0$ cancel $W_v$ in the universal fraction field first, using \eqref{eq:sigma}. Formula \eqref{eq:regular} extends the result through its zero set. At $v=0$ the assertion is immediate. No inverse of $b$ was used.

For clarity, the standard division polynomial recurrences~\cite{silverman} have $\psi_j=Z^{[2\mid j]}P_j(x)$ for $Z=2y+L(x)$. With $F=Z^2$ and $\epsilon=[2\mid k]$ they read
\begin{align*}
 P_{2k+1}&=F^{2\epsilon}P_{k+2}P_k^3-
         F^{2(1-\epsilon)}P_{k-1}P_{k+1}^3 &&(k\ge2),\\
 P_{2k}&=P_k(P_{k+2}P_{k-1}^2-P_{k-2}P_{k+1}^2) &&(k\ge3).
\end{align*}
For reference let $b_2=a_1^2+4a_2$, $b_4=2a_4+a_1a_3$, $b_6=a_3^2+4a_6$ and $b_8=a_1^2a_6+4a_2a_6-a_1a_3a_4+a_2a_3^2-a_4^2$. The initial values, obtained also from \eqref{eq:conf} in rank one, are $P_1=P_2=1$ and
\begin{align*}
 P_3&=3x^4+b_2x^3+3b_4x^2+3b_6x+b_8,\\
 P_4&=2x^6+b_2x^5+5b_4x^4+10b_6x^3+10b_8x^2+
         (b_2b_8-b_4b_6)x+b_4b_8-b_6^2 .
\end{align*}
The recurrences follow from \eqref{eq:ward} on $(k+1,k,1)$ and $(k+1,k-1,1)$, reducing $Z^2=F$ before specialization. Over the complex generic curve, $\psi_j\sim jz^{1-j^2}$, $x\sim z^{-2}$, $Z\sim2z^{-3}$ at zero. This also checks the leading coefficient for odd $j$. With the usual weights $2$ for $x$ and $i$ for $a_i$, $P_j$ is homogeneous of weight $j^2-1-3[2\mid j]$. Thus every $c_j$ in \eqref{eq:regular} has degree at most $b^2-1$ in the base coefficients. Lemma~\ref{lemma:net} applied at $v,v\pm e$ shows that
\begin{equation}\label{eq:quotientdegree}
 D^{(H+2)^2 b^2} C_{b,v}\in\cA,\qquad
 \wt\deg\big(D^{(H+2)^2 b^2}C_{b,v}\big)\le 30s^2(H+2)^2b^2 .
\end{equation}
Here $H\ge1$ bounds $\|v\|_1$. Indeed, clearing $X_v$ and $W_v^2$ by $D^{2(H+2)^2}$ bounds the weighted degrees by $49s^2(H+2)^2$. The homogeneous degree $l_b$ gives the asserted bound with room for one further factor $D^{(H+2)^2}$.

\subsection{Telescoping without dividing at a zero}

Let $M$ be an odd integer prime to $p$ annihilating the points. Fix a chain
$0=A_0<A_1<\cdots<A_t=M$ with odd differences $b_j=A_{j+1}-A_j$. The symbols $A_j$ here are integer endpoints. Define
\begin{equation}\label{eq:weight}
 \Omega(v)=\sum_{j<t} C_{b_j,v}\,
 W_{(A_{j+1}+A_j)v+2e}
 \prod_{\substack{0\le h\le t\\ h\ne j,j+1}}W_{A_hv+e}^2 .
\end{equation}
\begin{proposition}\label{proposition:gate}
The regular identity
\[
 \Omega(v)=C_{M,v}\,W_{Mv+2e}\prod_{h=1}^{t-1}W_{A_hv+e}^2
\]
holds even if a partial product vanishes. Under the annihilation hypothesis, $\Omega(v)\ne0$ exactly when $R_v=O$.
\end{proposition}
\begin{proof}
Write $p_j=W_{A_jv+e}^2$ and $q_j=W_{A_jv+2e}W_{A_jv}$. In \eqref{eq:ward} use the triple $A_{j+1}v+e,A_jv+e,e$. This gives
\[
 q_{j+1}p_j-q_jp_{j+1}=W_{b_j v}W_{(A_{j+1}+A_j)v+2e}.
\]
Multiply by the other $p_h$ and sum. Since $q_0=0$ and $p_0=1$, only the term at $t$ remains. Cancel the common $W_v$ universally for $v\ne0$, as above. At the zero vector use $\sum_j b_j=M$. If $R_v\ne O$, \eqref{eq:composition} forces $C_{M,v}=0$. Otherwise \eqref{eq:hit} is a unit and the other factors correspond to $R_1$ and $[2]R_1$, both nonzero by the assumptions on the points.
\end{proof}

\begin{example}\label{example:thirteen}
On $y^2=x^3+x+1$ over $\F_{13}$ the point $(4,2)$ has order nine. For the rank-one net and endpoints $0,1,4,9$ one gets
\[
\begin{array}{c|rrr|r}
 i& b_0=1 & b_1=3 & b_2=5 & \Omega(i)\\ \hline
 0&4&12&7&10\\
 1&12&9&5&0\\
 8&9&4&0&0\\
 9&12&10&8&4
\end{array}
\]
The entry $p_1$ is zero at $i=8$. At $0$ and $9$ the represented point is the same, but the weights differ. The search below uses only one surviving contribution at the decisive step.
\end{example}

%% file: search.tex
\section{Finding the order and the least representative}\label{sec:search}

\subsection{Removing two primary components}

Compute $N_E=\#E(k)$ in polynomial bit time by Schoof's method~\cite{schoof}. The fixed family of smooth projective Weierstrass cubics also fits the polynomial point-counting result of~\cite[Theorem F]{pila}. Field operations take polynomial bit time by reduction modulo $f$ and polynomial Euclidean inversion. By Hasse's bound $N_E\le(\sqrt q+1)^2\le4q<2^n$. One implementation works for odd primes $\ell\ne p$ with the algebra
\[
 k[x,y]/(\psi_\ell(x),y^2+L(x)y-N(x)).
\]
It is finite \'etale of dimension $\ell^2-1$ by separability of $[\ell]$ and the distinct pairs of nonzero geometric $\ell$-torsion points. For each $j\bmod\ell$ test
$\pi^2 R+[q]R=[j]\pi R$ for the generic point $R$, with $\pi$ the $q$-power Frobenius. Only the trace class works on all components. If a denominator or equality test separates components, split by the kernel and image of multiplication by the element in question. Over the product of fields these are complementary ideals. Their dimensions add, and linear algebra suffices. Small primes of polynomial size whose product exceeds $4\sqrt q$ determine the trace by Hasse's bound. Taking primes by trial division suffices, as in the elementary counting estimate of Section~\ref{sec:arithmetic}. Successive squaring for Frobenius and arithmetic on the quotient algebras take polynomial bit time. This procedure works also in small characteristic.

Remove the exact powers of $2$ and $p$ from $N_E$, counting the prime $2$ only once if $p=2$. The remaining divisor $M$ is odd and prime to $p$. For each nontrivial block $N_j$ multiply both points by $N_E/N_j$. These multipliers have gcd one. Solve each projected problem, retaining its actual base order $r_j$. A failure excludes a global solution. For the joint output continue to compute the order in every block even if the logarithm is already known to be absent. Otherwise the classes combine by CRT modulo $\prod r_j=\ord(P)$, because $r_j\mid N_j$ and the blocks are pairwise coprime. This remains valid for a noncyclic point group. The trivial group and zero points are handled directly. If the base is zero its order is one. Otherwise a zero target has logarithm zero but the order computation still proceeds.

For a block $\ell^a$ with $\ell=2$ or $p$, use the digit recovery of Pohlig and Hellman~\cite[Section~IV]{pohlig} in additive notation. Find the base order $\ell^b$ by repeated multiplication, and check $[\ell^b]Q=O$ in this block. If $b>0$, starting with $x_0=0$ solve successively
\[
 [\ell^{b-1-j}](Q-[x_j]P)=[c_j]([\ell^{b-1}]P),\qquad
 x_{j+1}=x_j+\ell^j c_j,\quad 0\le c_j<\ell.
\]
At each step the left side is $\ell$-torsion. Reject if the digit does not exist and verify the final equation. For $\ell=2,3$ direct comparison suffices.

For $\ell=p>3$ pass to short form $y^2=x^3+Ax+B_0$. Use the logarithmic differential of Semaev~\cite{semaev}. For a nonzero $p$-torsion point $R$ take $f_R$ with divisor $p[R]-p[O]$. Since all multiplicities vanish in $k$, $df_R/f_R=c(R)\omega$ is regular, where $\omega=-dx/(2y)$. Put $c(O)=0$. The map $c$ is additive because $f_R f_{R'}/f_{R+R'}$ is a constant times the $p$th power of the ratio of a line to a vertical line, with the usual vertical and identity conventions. Its kernel is trivial. Indeed $df_R=0$ implies $f_R\in k(E)^p$ by separability of $x$ and $[k(E):k(E)^p]=p$. This would make $[R]-[O]$ principal.

For a deterministic evaluation use $w=x/y$ at $O$. Then $x=w^{-2}(1+O(w^4))$, $y=w^{-3}(1+O(w^4))$, $\omega=(1+O(w^4))dw$. In Miller's addition chain~\cite[Algorithm~1]{miller} for the divisor $j[R]-[jR]-(j-1)[O]$, record the linear coefficient after factoring out the leading monomial of each function in $w$. Multiplication adds the coefficients. A nonvertical chord or tangent of slope $\lambda$ contributes $-\lambda$, and a vertical line contributes zero. The final coefficient at $j=p$ is $c(R)$. This needs $O(\log p)$ field operations. Divide the two nonzero differential coordinates as appropriate, taking zero directly for a zero target, then test for a prime-field digit and verify the point equation.

\subsection{A query on a sphere}

Choose the following integers, computed by exact comparisons,
\begin{equation}\label{eq:parameters}
\begin{gathered}
 a=\lceil\sqrt n\rceil,\quad
 d=\left\lceil\sqrt{12n/\lceil\log_2 n\rceil}\right\rceil,\quad
 g=\lceil a/d\rceil,\quad
 A_{\rm rad}=2^{\lceil n/(2a)\rceil},\\
 B=A_{\rm rad}^2+1,\qquad Y=B^g.
\end{gathered}
\end{equation}
In particular $B$ is odd, $B^a>2^n$ and $Y^d\ge B^a$. We have $\log_2 B=n/a+O(1)$ and $gd\le a+d$. These give \eqref{eq:scalesintro}. The choice does not depend on the characteristic. Bounded input sizes can always be handled by repeated point addition.

From now on use the remaining odd block and write $P,Q$ for its points. Both are killed by $M<2^n$. The actual order $r$ of $P$ is unknown. We need only sums of \eqref{eq:weight} with
\begin{equation}\label{eq:sphere}
\begin{gathered}
 i=C+\val(x),\qquad \val(x)=\sum_{j=0}^{k_0-1} B^j x_j,\\
 x\in\Z^{k_0},\quad \norm{x}^2=J\le J_*=\frac{a(B-1)^2}{4},
 \qquad 0\le k_0\le a .
\end{gathered}
\end{equation}
We use $v=i$ on $P$ for the order and $v=(i,-1)$ on $P,Q$ for search. In the latter case test $Q=O,\pm P$ first. All other input columns satisfy the hypotheses of Section~\ref{sec:nets}.

\begin{lemma}[Isolation]\label{lemma:isolation}
If $|i-C|\le(B^{k_0}-1)/2$, among all representations in \eqref{eq:sphere} with unrestricted squared norm the unique shortest one is the balanced expansion, with $|x_j|\le (B-1)/2$. Every other one has squared norm larger by at least two.
\end{lemma}
\begin{proof}
Adding $(B-1)/2$ to each digit gives the usual complete expansion. A difference of two representations has the form $u_j=B t_{j+1}-t_j$ with $t_0=t_{k_0}=0$ and integer carries, by successive reduction modulo $B$. Writing $\Delta_j=t_{j+1}-t_j$ gives
\[
 \sum_j u_j^2=(B-1)^2\sum_j t_{j+1}^2+B\sum_j\Delta_j^2,\qquad
 \sum_j|u_j|\le(B-1)\sum_j|t_{j+1}|+\sum_j|\Delta_j|.
\]
Thus $\|x+u\|^2-\|x\|^2\ge\sum_j (u_j^2-(B-1)|u_j|)\ge\sum_j|\Delta_j|$. A nonzero carry sequence starts and ends at zero and has total variation at least two.
\end{proof}

A nonzero sum on a sphere yields a witness. Try all $|x_{k_0-1}|\le\sqrt{J}$ and fix one with a nonzero subsum. Update $J,C,k_0$ and continue to dimension zero. This costs at most $a(2\lfloor\sqrt{J_*}\rfloor+1)$ more queries. There may be cancellation on other spheres.

\head{Order}
Test positive multiples up to $8aB$ directly, solving the whole component by enumeration if a return occurs. Otherwise try
\[
  1\le k_0<a,\quad 4a\le A\le 8aB+1,\quad C=A B^{k_0},\quad 0\le J\le J_*.
\]
Every represented integer is positive, since $|\val(x)|\le\sqrt a(B^{k_0}-1)/2$. Take the least witness extracted from all nonzero sums. To see that it is $r$, take the largest $k_0$ such that $8aB^{k_0}\le r$. It exists and is less than $a$. Round $r/B^{k_0}$ to the nearest integer $A$. Then $|r-C|\le(B^{k_0}-1)/2$ by oddness of $B$. This entire family of spheres lies in $(0,2r)$. Only $r$ can contribute and its shortest representation is unique. Proposition~\ref{proposition:gate} therefore supplies a nonzero sum.

\head{Logarithm}
Keep that $k_0$, now known. Try $C=A B^{k_0}$ for $0\le A\le\lceil r/B^{k_0}\rceil$ and the same range of $J$. Each family at one center spans an interval of width at most $\sqrt a(B^{k_0}-1)<r$. Every solution in $[0,r)$ has a nearby center with a balanced representation. Its shortest sphere has exactly one nonzero term. Thus all sums vanish exactly in the no-solution case. Reduce any witness modulo $r$ to the least nonnegative representative and check it. There are at most $\SM$ queries including recovery.

\subsection{Large multiples with short coefficients}

In the base-$Y$ expansion of $M$, split each nonzero even digit $c$ as $(c-1)+1$. Add the resulting positive odd digits times their place values to form the chain of \eqref{eq:weight}. There are at most $2d$ steps. Each term contains at most $4d-1$ ordinary nets and, by \eqref{eq:composition}, at most $d$ small quotients, since
\begin{equation}\label{eq:chain}
 C_{cY^h,v}=C_{c,Y^h v}\prod_{j<h} C_{Y,Y^jv}.
\end{equation}
A factor with $c=1$ costs nothing.

Use integer columns $B^j e_1$ and, if needed, $Y^j e_2$ in the original index lattice. For each ordinary index multiply the base-$Y$ coefficients of the fixed endpoint by the base-$B$ coefficients of the unknown integer, retaining the convolution without carries. Coefficients of an endpoint are $O(Y)$, and each digit of the input or of a fixed center is at most $\SM$. The fixed centers after extraction have $O(a)$ base-$B$ digits since their absolute values are at most $(10aB+2)B^a$. Hence $O(a+gd)=O(\sqrt n)$ columns suffice. For quotient indices only a shift by $Y^j$ is needed.

Keep the first column $e_1$. Shift each other column by a small multiple of $e_1$ to avoid $O$ and all previous points and their negatives, and subtract the corresponding multiple from the coefficient of the first column. For column $j$ there are at most $2j-1$ exclusions. Try shifts $0,1,\ldots,2j-1$. They give distinct points when $r>2j-1$, which holds eventually since $r>8aB$ and $j=O(a)$. In the odd block every nonidentity point automatically has $Z_j\ne0$. Bounded input sizes throughout the proof can be handled by enumeration.

For column matrix $T$ with columns $t_j$, put $\widetilde W$ for the new net. The change of variables~\cite[Proposition~4.3]{stange} is
\begin{align}
 W_{Tv}&=\mathcal J(v)\widetilde W_v,&
 \mathcal J(v)&=\prod_j W_{t_j}^{A_j(v)}
                  \prod_{i<j} W_{t_i+t_j}^{v_i v_j}, \label{eq:change}\\
 C_{b,Tv}&=\mathcal J(v)^{b^2-1}\widetilde C_{b,v}. \label{eq:changeq}
\end{align}
The first line follows directly by cancelling the sigma factors in \eqref{eq:sigma}. Both sides are regular where the new points are admissible, so the equality specializes. The second follows from \eqref{eq:regular} because $\mathcal J(e_1)=1$ and $\mathcal J(v+e_1)\mathcal J(v-e_1)=\mathcal J(v)^2$. Thus $X$ and $W^2$ acquire the same factor before the homogeneous substitution. All fixed bases here are nonzero.

For a net of rank at most two evaluate a fixed large index $v$ by choosing $b$ to be its vector of residues modulo two if any entry is odd, and $2e_1$ otherwise. Then $W_b$ is $1$ or $Z_1$. Set $u=(v+b)/2$, $w=(v-b)/2$. By \eqref{eq:ward},
\[
 W_vW_b=W_{u+e}W_{u-e}W_w^2-W_{w+e}W_{w-e}W_u^2 .
\]
All indices at depth $j$ are within distance four in maximum norm of $v/2^j$. Memoization leaves a bounded number per level. Use \eqref{eq:conf} for the bounded base cases. In particular the precomputation takes polynomial bit time in $n$.

Dropping tildes, each query is a sum of $\SM$ expressions of the form
\begin{equation}\label{eq:normal}
 \sum_{\norm{x}^2=J}
 \prod_{\mu=1}^{h_0} W_{v_\mu(x)}
 \prod_{\nu=1}^{h_1} C_{b_\nu,w_\nu(x)}
 \prod_\rho c_\rho^{Q_\rho(x)} .
\end{equation}
The indices are integral affine functions, $h_0\le4d-1$, $h_1\le d$, $b_\nu\le Y$ are positive odd, and $c_\rho\in k^\times$. The $Q_\rho$ are integer-valued of degree at most two, with polynomial bit length. On the sphere the two index norms have respective bounds $H_W\le Y\SM$ and $H_C\le\SM$. These different bounds will be used before expanding a quotient.

Here and below the bounds can be formed without iterating through a sphere. For example for $v=v_0+\sum x_j v_j'$ take $\|v_0\|_1+\lceil\sqrt J\rceil\sum_j\|v_j'\|_1$, and increase to at least one. For quotient indices the convolution in \eqref{eq:chain} shifts positions without multiplying the digit sizes by $b_\nu$. That multiplication is charged later, only once.

%% file: tate.tex
\section{One common degeneration over the input field}\label{sec:tate}

The aim is to compute \eqref{eq:normal} without expanding a multivariate polynomial table whose size is exponential in the number of points. All points and factors move with the same variable $S$. We first identify a polynomial of bounded degree whose value at $S=1$ gives the answer. Its expansion is computed at $S=0$.

\subsection{Projection to the chosen ordinates}

Choose $u_j\in k^\times$ different from $\pm1$ and pairwise distinct up to inversion. Only $O(s)$ exclusions are needed. Put
\[
 \xi_j=\frac{u_j}{(1-u_j)^2},\qquad
 \eta_j=\frac{u_j^2}{(1-u_j)^3}.
\]
On the nodal curve $y^2+xy=x^3$, the two ordinates at $\xi_j$ are $\eta_j,-\xi_j-\eta_j$. Their difference is $u_j(1+u_j)/(1-u_j)^3$. Move from this curve to \eqref{eq:curve} by
\begin{equation}\label{eq:family}
\begin{aligned}
 a_1(S)&=1+(a_1-1)S,&a_i(S)&=a_iS\quad(i=2,3,4),\\
 a_6(S)&=S+(a_6-1)S^2,&x_j(S)&=\xi_j+(x_j-\xi_j)S .
\end{aligned}
\end{equation}
Then $D(0)D(1)\ne0$. Indeed $\xi_j-\xi_i=(u_j-u_i)(1-u_i u_j)/((1-u_i)^2(1-u_j)^2)$. Here and below $D(S)$ is the base polynomial defined in Section~\ref{sec:nets} after substitution. Write $E_S$ for the family. The usual invariants satisfy $c_4(E_S)=1+O(S)$, $c_6(E_S)=-1+O(S)$, $\Delta(E_S)=-S+O(S^2)$.

For one sum \eqref{eq:normal} let
\[
 e_0=h_0H_W^2+(H_C+2)^2\sum_{\nu=1}^{h_1} b_\nu^2.
\]
Use integer upper bounds for $H_W,H_C$. Multiply by $D(S)^{e_0}$, keeping the external powers of the $c_\rho$ as constants in $k$. By Lemma~\ref{lemma:net} and \eqref{eq:quotientdegree}, after reduction in the free basis the result is
\[
 \sum_{I\subseteq\{1,\ldots,s\}}F_I(S)\prod_{i\in I} Y_i,\qquad
 G(S)=\sum_I F_I(S)\prod_{i\in I} y_i .
\]
Here $Y_i$ denotes the variable ordinate at $x_i(S)$ and $y_i$ is its \emph{input} value. The second operation is linear on the free basis. At $S=1$ it is an evaluation homomorphism. Before this specialization we use only linearity. Thus the desired answer is $G(1)/D(1)^{e_0}$. An integer $K$ can be chosen with
\begin{equation}\label{eq:K}
 K\ge \max(4Y^2,128s^2(e_0+1)),\qquad K\le Y^2\SM,\qquad \deg G\le K .
\end{equation}
After clearing, the product has weighted degree at most $30s^2e_0$ by the two degree bounds and the free-basis reductions. The base indeterminates are replaced by polynomials of degree at most two, so $\deg G\le60s^2e_0$. One may use the ceiling of the displayed maximum.

Let $Y_i^\pm(S)$ be the unique formal branches at zero. The difference is a unit. On each branch vector $\epsilon$ evaluate the uncleared sum $H_\epsilon(S)$, and put
\begin{equation}\label{eq:branch}
 W_\epsilon(S)=D(S)^{e_0}
       \prod_{i=1}^s\frac{y_i-Y_i^{-\epsilon_i}(S)}
                      {Y_i^{\epsilon_i}(S)-Y_i^{-\epsilon_i}(S)} .
\end{equation}
Two-point interpolation in every ordinate gives $G=\sum_\epsilon W_\epsilon H_\epsilon$. The same branch is used in every factor involving a given column. There are $2^s\le\SM$ choices. It suffices to compute the sum modulo $S^{K+1}$.

\subsection{Integral Tate formulas}

Let $S_j(t)=\sum_{a\ge1}a^jt^a/(1-t^a)$. On the Tate equation
\[
 Y^2+XY=X^3+A_4(t)X+A_6(t),\qquad
 A_4=-5S_3,\qquad A_6=-(5S_3+7S_5)/12,
\]
the division by twelve is made over the integers before reduction. For every integer $a$, $12$ divides $a^3(5+7a^2)$. The standard coordinates~\cite{tate} are
\begin{align}
 X(U,t)&=\frac{U}{(1-U)^2}+\sum_{a,k\ge1}k t^{ak}(U^k+U^{-k}-2),\label{eq:tatex}\\
 Y(U,t)&=\frac{U^2}{(1-U)^3}
  +\sum_{a,k\ge1}t^{ak}\left(\binom{k}{2}U^k-\binom{k+1}{2}U^{-k}+k\right).
 \label{eq:tatey}
\end{align}
The second identity follows over characteristic zero from $2Y+X=U\partial_U X$. Its integral expression works in characteristic two.

Seek a change of coordinates
\[
 x=\gamma^2X+r,\qquad y=\gamma^3Y+w\gamma^2 X+z
\]
from this equation to $E_S$. With all $a_i=a_i(S)$ the five equations are
\begin{align*}
 a_1+2w-\gamma&=0,\\
 a_2-wa_1+3r-w^2&=0,\\
 a_3+ra_1+2z&=0,\\
 a_4-wa_3+2ra_2-(z+rw)a_1+3r^2-2wz-\gamma^4 A_4&=0,\\
 a_6+ra_4+r^2a_2+r^3-za_3-rza_1-z^2-\gamma^6 A_6&=0 .
\end{align*}
At $(\gamma,w,r,z,t)=(1,0,0,0,0)$ and $S=0$ their Jacobian is
\[
 \begin{pmatrix}
 -1&2&0&0&0\\0&-1&3&0&0\\0&0&1&2&0\\0&0&0&-1&5\\0&0&0&0&1
 \end{pmatrix}
.
\]
The matrix is upper triangular with diagonal $-1,-1,1,-1,1$. It is unimodular. Coefficient recursion gives a unique solution in $k[[S]]$ with $t(S)=-S+O(S^2)$. In particular $S(t)$ exists. Solve $x_j(S)=\gamma^2X(U_j,t)+r$ with $U_j(0)=u_j^{\epsilon_j}$. The initial derivative $(1+U)/(1-U)^3$ is a unit. The resulting ordinate is the unique $Y_j^{\epsilon_j}$.

\subsection{The net and its regular quotient on every branch}

Set $T_l=l(l-1)/2$ for all integers $l$ and define
\[
 \Th(Z,t)=\sum_{l\in\Z}(-1)^l t^{T_l} Z^l,\qquad
 \Lambda(t)=\prod_{a\ge1}(1-t^a)^3,\qquad
 \HH_b(Z,t)=\Th(Z^b,t)/\Th(Z,t).
\]
For $Z_v^*=\prod_j U_j^{v_j}$ and
$G_v^*=\prod_j\Th(U_j,t)^{A_j(v)}
          \prod_{i<j}\Th(U_i U_j,t)^{v_iv_j}$,
the latter a unit, the formulas are
\begin{align}
 W_v&=(\gamma\Lambda)^{D_v-1}\prod_j U_j^{T_{v_j}}
           (G_v^*)^{-1}\Th(Z_v^*,t), \label{eq:tatenet}\\
 C_{b,v}&=(\gamma\Lambda)^{(b^2-1)D_v}
      \prod_j U_j^{T_{b v_j}-T_{v_j}}
           (G_v^*)^{1-b^2}\HH_b(Z_v^*,t). \label{eq:tatequot}
\end{align}
In particular neither line requires testing a variable $Z_v^*(0)$ for equality to one.

\begin{proof}
Over the complex numbers with $0<|t|<1$ write $U=\exp(-z)$ and use periods $2\pi\ii,\log t$. Comparing the polar part and the constant term in \eqref{eq:tatex} gives $X+1/12=\wp(z)$ and $2Y+X=-\wp'(z)$. The Jacobi triple product~\cite{jacobi} gives
\[
 \Th(Z,t)=(1-Z)\prod_{a\ge1}(1-t^a)(1-t^a Z)(1-t^a/Z).
\]
Consequently $e^{z/2}\Th(e^{-z},t)/\Lambda(t)$ is odd with derivative one at zero and has precisely the simple zeros of $\sigma$. Its quotient by $\sigma$ is $\exp(cz^2)$, since the second logarithmic derivative of this quotient is entire and periodic by $\Th(tZ,t)=-Z^{-1}\Th(Z,t)$. The exponent cancels in \eqref{eq:sigma} by
\[
  \left(\sum_j v_j z_j\right)^2
   =\sum_j A_j(v)z_j^2+\sum_{i<j}v_i v_j(z_i+z_j)^2.
\]
Scaling the lattice by $\gamma^{-1}$ contributes $\gamma^{D_v-1}$. Collecting the remaining factors gives \eqref{eq:tatenet}, including the sign. Write $J(Z,t)=\Th(Z,t)/(1-Z)$. The triple product gives $J\in1+t\Z[Z,Z^{-1}][[t]]$ and
\[
 \HH_b(Z,t)=(1+Z+\cdots+Z^{b-1})J(Z^b,t)J(Z,t)^{-1}.
\]
In particular $\HH_b(1,t)=b$, including when $p$ divides $b$ after reduction.

To specialize, first use independent indeterminates for the nodal parameters and the input base coefficients and abscissas. Every initial denominator in the recursions is invertible after localizing the integer polynomial ring at the $u_i$, $1\pm u_i$, $u_i-u_j$ and $1-u_i u_j$ for distinct indices. The Jacobian has determinant $-1$. The identities hold coefficientwise in characteristic zero by the analytic calculation for generic parameters, or by expanding convergent series near the node. The localized ring is a domain with no integer torsion. By \eqref{eq:conf} this first proves \eqref{eq:tatenet} in its power series ring. For $v\ne0$ the constant term of the variable theta factor, $1-\prod_j u_j^{\epsilon_j v_j}$, is nonzero in this domain. Multiply the proposed right side of \eqref{eq:tatequot} by $W_v$ and use \eqref{eq:composition}, then cancel in the domain. For $v=0$ both sides are $b$ by $X_0=1$. Now specialize to the given field, including at any vanishing argument of the original denominator.
\end{proof}

\subsection{Three indices and one signed difference}

The quotient contributes one direction condition, expressed as a difference of two half-lines. With
$\chi(\nu,k)=\ind_{\nu\ge0}-\ind_{k<0}$, put
\begin{equation}\label{eq:cone}
 \Lambda(t)\HH_b(Z,t)=\sum_{l,\nu,k\in\Z}
      (-1)^{l+\nu}\chi(\nu,k)t^{T_l+T_{\nu+1}+\nu k} Z^{bl+k}.
\end{equation}
The $\nu=0$ part is paired before evaluation. More explicitly, pair
\begin{equation}\label{eq:reflection}
          (l,k)\longleftrightarrow(1-l,k+b(2l-1))
\end{equation}
whenever both geometric indices are nonnegative. The exponent and the Laurent index are unchanged, with opposite signs. What remains has $l=-j$, $j\ge0$, $0\le k<b(2j+1)$. Every coefficient is then finite.

To prove \eqref{eq:cone}, the meromorphic series
$\sum_{\nu\in\Z}(-1)^\nu t^{T_{\nu+1}}/(1-t^\nu Z)$
has product with $\Th(Z,t)$ invariant under $Z\mapsto tZ$. Indeed shift $\nu$ and use $\Th(1,t)=0$. The product has no poles on the compact torus and its value at $Z=1$ is $\Lambda(t)$. Expand the positive and negative denominators in their respective directions on $|t|<|Z|<1$. The term at zero is $\Th(Z^b,t)/(1-Z)$ and gives precisely the finite pairing above. All resulting coefficients are integral, so the identity also holds after reduction. In a product of quotients one may pair at the first eligible position. Section~\ref{sec:shells} gives a finite truncation preserving this cancellation.

%% file: shells.tex
\section{A rational identity for many digits at once}\label{sec:shells}

A geometric index $k$ in \eqref{eq:cone} can have size of order $Y^2\SM$. Ordinary base-$B$ digits would create one interval per place. We use redundant digits and a single quadratic test for \emph{all} coordinates at each level. The identity that makes this possible is over $\Q$. The next section explains how to use it even when the denominators are divisible by the input characteristic.

\subsection{An identity on simultaneous residue classes}

Let $A\ge2$ be even, $B=A^2+1$ and $N_0=4B$. For $h\ge1$ and $z\in(\Z/B)^h$ define
\[
 R(v,w)=\|v\|^2+\|w\|^2,\qquad
 a_j(z)=\#\{(v,w)\in\Z^{2h}:v+Aw\equiv z\bmod B,\ R(v,w)=j\}.
\]

\begin{lemma}[Common weights]\label{lemma:shells}
Put $H_h=\lfloor hN_0^2/12\rfloor$. There are rational numbers $c_0,\ldots,c_{H_h}$ such that
\begin{equation}\label{eq:shellid}
                 \sum_{j=0}^{H_h} c_j a_j(z)=1
                 \qquad\text{for every }z .
\end{equation}
The weights and a positive common denominator of polynomial bit length can be found in $(B+h)^{O(1)}$ bit operations.
\end{lemma}

\begin{proof}
Give $\Z^2$ the squared norm $2(v^2+w^2)$. The lattice $L_B$ defined by the zero residue has basis $(B,0),(-A,1)$ and Gram matrix
\[
 G=2B\begin{pmatrix}B&-A\\-A&1\end{pmatrix},
 \quad \det G=4B^2,\qquad N_0G^{-1}=2\begin{pmatrix}1&A\\A&B\end{pmatrix}.
\]
Write $L=L_B^h$, $\cD=L^\vee/L$ and $Q_L(x)=\langle x,x\rangle/2$. The pairing $\beta$ on $\cD$ modulo one is nondegenerate. The quadratic form $Q_L$ on $\cD$ takes values in $\frac1{N_0}\Z/\Z$, and $N_0\cD=0$. Since $L\subseteq\Z^{2h}\subseteq L^\vee$, each $z$ picks out a coset $\delta_z$ on which $Q_L$ is integral.

For $\Im\tau>0$ put $\ee(t)=\exp(2\pi\ii t)$ and
\[
 \theta_\delta(\tau)=\sum_{x\in L+\delta}\ee(\tau Q_L(x)).
\]
The coefficients of $\theta_{\delta_z}$ at infinity are $a_j(z)$. For $M=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)\in\SL_2(\Z)$ let $F|_h M=(c\tau+d)^{-h}F(M\tau)$. Put $T:\tau\mapsto\tau+1$, $S_0:\tau\mapsto-1/\tau$. On the column of theta functions these generators act by the standard Weil matrices for a finite quadratic module~\cite[Definition~5.1]{stromberg}. In our conventions they are
\begin{align*}
 U_T e_\delta&=\ee(Q_L(\delta))e_\delta,\\
 U_{S_0} e_\delta&=\frac{(-\ii)^h}{\sqrt{|\cD|}}
          \sum_{\gamma\in\cD}\ee(-\beta(\gamma,\delta))e_\gamma .
\end{align*}
The first is immediate. For the second apply Poisson summation~\cite[pp.~2--4]{elkies} to the Gaussian on the translate. The covolume is $\sqrt{|\cD|}$ and the rank is $2h$. The two Fourier signs agree on the theta column because $\theta_{-\gamma}=\theta_\gamma$. Use the displayed negative sign for the matrix. In particular every transform is bounded at infinity and
\begin{equation}\label{eq:othercusp}
  [\mathfrak q^0](\theta_{\delta_z}|_h S_0)
       =\frac{(-\ii)^h}{(2B)^h},
\end{equation}
where $\mathfrak q=\ee(\tau)$. Only the zero coset contributes a constant term.

\head{A common multiplier}
We verify the congruence subgroup needed for the degree bound. For $a\in\cD$ put
\[
 X_a e_z=e_{z+a},\qquad Z_a e_z=\ee(\beta(a,z))e_z,\qquad
 V_{r,s}(a)=\ee(rsQ_L(a))X_{ra}Z_{sa}.
\]
Conjugation by $U_T$ changes $(r,s)$ to $(r,r+s)$ and conjugation by $U_{S_0}$ changes it to $(s,-r)$. Indeed the latter sends $X_{ra}$ to $Z_{-ra}$ and $Z_{sa}$ to $X_{sa}$, and reversing their order contributes $\ee(-2rsQ_L(a))$. For a word representing $M$ the action on the column $(r,s)^t$ is therefore $J M J$, where $J$ exchanges the coordinates. The operators $V_{r,s}(a)$ depend only on $(r,s)\bmod N_0$.

If $M\equiv I\bmod N_0$ the word matrix commutes with every $X_a,Z_a$. The $Z_a$ force it to be diagonal by nondegeneracy, and the $X_a$ force the diagonal entries to agree. For $M\in\Gamma_1(N_0)$, meaning $M\equiv T^b\bmod N_0$ for some $b$, the word matrix is a scalar times $U_T^b$. Consequently every integral component of the theta column transforms by the same scalar. This argument works for any word for $M$.

\head{A finite vanishing test}
Suppose $F=\sum_z b_z\theta_{\delta_z}$ is nonzero. Let $m_0=[\SL_2(\Z):\Gamma_1(N_0)]\le N_0^2$, since the bottom row modulo $N_0$ determines a left orbit under $\Gamma_1(N_0)$. Take the product of $F|_h M$ over representatives of $\Gamma_1(N_0)\backslash\SL_2(\Z)$, including the identity. It is nonzero and transforms under the full group by a character, since the factors are permuted up to constants. The relations $S_0^4=I$ and $S_0^2=(S_0T)^3$ show that the twelfth power of the character is trivial. The twelfth power of the product is a holomorphic form of weight $12hm_0$ for the full group. By the valence formula~\cite[Theorem 2.11]{stein} its order at infinity is at most $hm_0$. It is at least $12\ord_\infty F$ because the other factors are bounded. Hence vanishing through $H_h$ forces $F=0$.

By \eqref{eq:othercusp} a relation on the truncated coefficient vectors must have $\sum_z b_z=0$. Over $\Q$ the functional sending each vector to one is therefore well defined on the span. Extending to the whole vector space gives \eqref{eq:shellid}.

\head{Constructing the weights}
In $\Q[X]/(X^{H_h+1})$ enumerate the one-coordinate polynomials $V_b$ for each residue $b$, by trying $|v|,|w|\le\sqrt{H_h}$. In the direct sum of this ring and $\Q$, start with $(1,1)$. At each of $h$ stages send a basis through the $B$ linear maps $(V,c)\mapsto(VV_b,c)$ and retain a maximal independent sublist of the images. All partial products use the same truncation. At the last stage these pairs span all the required pairs, with at most $H_h+2$ retained. Solve for the functional on this list. Its values then hold on the entire span.

Each retained vector is an actual product with coefficients at most $(1+2\sqrt{H_h})^{2h}$. Exact elimination with minor bounds gives polynomial bit lengths, including denominators. More explicitly one can use a nonsingular minor for the pivot columns of the final system, set the other unknowns to zero and take the absolute determinant of that minor as common denominator. This gives the claimed deterministic bit bound.
\end{proof}

\begin{example}\label{example:weights}
For $A=2$, $h=2$ we have $B=5$ and $H_h=66$. Take $c_0=1$, $c_2=-15$, $c_{66}=1/3$ and zero elsewhere. Enumeration in $[-8,8]^4$ gives $(a_0,a_2,a_{66})=(1,0,0)$ for the zero label and $(0,1,48)$ for all other labels. This identity will also serve in characteristic three, where the last weight has no direct reduction.
\end{example}

\subsection{Splitting a signed cone by slope}

In \eqref{eq:cone} put $E_l=T_l+T_{\nu+1}+\nu k$, $w=bl+k$. Use
\[
 H_0=\ind_{\nu\ge0},\qquad
 H_\lambda=\ind_{2\nu\ge\lambda(2k+1)}\quad(0<\lambda<\infty),
 \qquad H_\infty=\ind_{k<0}.
\]
With $\lambda_j=B^{2j}/(4K)$ write the telescoping sum
\begin{equation}\label{eq:slope}
 \chi=(H_0-H_{\lambda_0})+
 \sum_{j=0}^{g-1}(H_{\lambda_j}-H_{\lambda_{j+1}})
 +(H_{\lambda_g}-H_\infty).
\end{equation}
For $k\ge0$ these indicators are nonincreasing in the ordered list, and for $k<0$ nondecreasing. Thus nonzero differences have the original signs. In their support,
$|\nu|\,|k+1/2|\le T_{\nu+1}+\nu k$ and $E_l\ge0$.
For terms of order at most $K$ this gives the following choices of coordinates and numbers of low digits.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Part & Coordinates & Numbers of levels\\
\midrule
Ordinary theta & $l$ & $g$\\
First difference, $\nu=0$ & $L=2l-1,\ w$ & $g,\ 2g$\\
Middle difference $j$ & $l,\nu,k$ & $g,\ j,\ 2g-j$\\
Last difference & $l,\nu,k$ & $g,\ g,\ g$\\
\bottomrule
\end{tabular}
\end{center}
Indeed in the first difference $\nu^2\le K\lambda_0=1/4$, and the paired remainder has $|L|\le5\sqrt K$, $|w|\le4K$, as $b\le\sqrt K$. In the middle range
$\lambda_j\le|\nu|/|k+1/2|\le\lambda_{j+1}$, so
$|\nu|\le B^{j+1}/2$ and $|k|\le1+2K/B^j$.
In the last range $|k|\le1+2K/Y$ and $|\nu|\le\sqrt{2K}$. In every part $|l|\le1+\sqrt{2K}$. The original indicator inequalities, not these upper bounds, determine which side includes an equality. Only the first part fixes $\nu$ exactly. For $\nu=0$ its test is $k\ge0$. Points with $\nu\ne0$ in that first difference have degree greater than $K$ and are omitted.

\subsection{One common ball at the top}

For a coordinate $y$ with the indicated number $m_y$ of levels write
\begin{equation}\label{eq:digits}
 y=\sum_{j<m_y} B^j(v_{yj}+u w_{yj})+B^{m_y} z_y.
\end{equation}
Here $u=A_{\rm rad}$. At level $j$ collect every active coordinate into a single group of size $h_j$. Impose $R_j\le H_{h_j}$ and multiply by the weight in \eqref{eq:shellid} at $R_j$. For each fixed tuple of output integers the total representation weight over $\Q$ is one. First sum over choices giving their required residues at the lowest level. For each choice the next target integers are obtained by subtracting and dividing by $B$. The same assertion at the next level proves the claim by induction. Different levels use separate weights. No independence of coordinates within a level is needed.

Let $H_*=\max_j H_{h_j}$, taking zero for an empty list. For every required output in the ranges above, and every representation satisfying the low-level constraints,
\[
 |z_y|\le |y|/B^{m_y}+(1+|u|)\sqrt{2H_*}/(B-1).
\]
The right side is at most $\SM$. Use one constraint $\sum_y z_y^2\le V_*$ with $V_*$ the sum of squares of the rounded upper bounds. It removes none of these representations. Conversely, for \emph{every} tuple satisfying the quadratic restrictions, \eqref{eq:digits} gives
\[
 |y|\le (1+|u|)\lceil\sqrt{H_*}\rceil
                 \frac{B^{m_y}-1}{B-1}
       +B^{m_y}\lceil\sqrt{V_*}\rceil
       \le B^{m_y}\SM .
\]
Use this larger bound for interpolation, including tuples whose exponents exceed $K$. In particular, even after separating the two indicators of a middle difference, $|\nu k|\le Y^2\SM$. In the first part $l=(L+1)/2$ and $k=w-bl$. Impose odd $L$ by solving for its lowest $v$-digit, which has coefficient one. If $L=v+\sum c_j z_j'$, put
$v=1+2z'-\sum (c_j\bmod2) z_j'$. This parametrization is bijective. Both $l$ and $k$ are integral affine functions in the new variables. The new variable is bounded by $\SM$ on the constrained set.

\begin{lemma}\label{lemma:finite}
For each fixed choice of differences, multiply the weights at a level by their positive common denominator. Let $D_{\rm w}$ be the product of these denominators. With the indicated restrictions the integer-weighted expansion agrees through degree $K$ with $D_{\rm w}$ times the contribution of that choice, including the paired interpretation at $\nu=0$. The assertion holds over any commutative coefficient ring for fixed unit bases. No separate condition on the total $t$-exponent is necessary. The number of integer variables is $O(\sqrt n)$ and each completely separated term uses at most $d$ affine intervals.
\end{lemma}
\begin{proof}
Before separating the two indicators in a difference all contributing exponents are nonnegative. An individual exponent above $K$ cannot contribute. For $\nu=0$, negate every digit and the top variable of $L$, leaving $w$ unchanged. This implements \eqref{eq:reflection}, preserves all quadratic constraints and weights, and reverses the sign. The parity substitution is a bijection on the set where this involution acts. In its new coordinates the free variable $z'$ for $L$ changes to $-1-z'$ as the other digits of $L$ change sign. Hence the enlarged support still cancels in pairs, including when several factors are present. Every required unpaired tuple is fully covered. Its total representation weight after clearing is $D_{\rm w}$ by the digit induction, an equality of integers. This reasoning holds before any specialization, since the powers of the units depend only on the represented integers. This proves equality modulo $t^{K+1}$.

The dimension is $O(a+gd)=O(\sqrt n)$. There are at most $(2g+4)^d$ choices of slopes and signs, bounded by $\SM$. For each choice one indicator per quotient remains. On the finite support a half-line can be cut to a finite interval by the digit bounds. Clear its rational coefficients by positive denominators first. The largest lengths have logarithm $O(\log K+\log\SM+\log n)=O(X_n)$. For example a finite slope gives $8K\nu-B^{2j}(2k+1)\ge0$, now an integral half-line test with a computable bound on the absolute value of its left side. The difference may be separated at a unit interpolation node as explained next. In particular a negative exponent from just one side is never treated as a negative power of a formal uniformizer.
\end{proof}

%% file: lifting.tex
\section{Interpolation before division by the common denominator}\label{sec:lifting}

Here the order of the operations matters. The rational weights of Lemma~\ref{lemma:shells} need not reduce to the input field. We first clear their denominators. If a denominator has a factor $p^e$, we compute with one more base-$p$ digit than $e$. The division will take place on the low coefficients of an interpolated polynomial.

\subsection{A common lift of the units}

Fix an entire sum of the form \eqref{eq:normal}, a branch in \eqref{eq:branch} and one choice of differences in \eqref{eq:slope}. Leave the sphere variable $x$ free. Express the branch sum in $t$ by substituting $S(t)$. Put the branch multiplier $W_\epsilon(S)$ aside until this sum has been recovered. The low-level weights have now been multiplied by their respective common denominators. Write
\[
 D_{\rm w}=p^e D',\quad p\nmid D',\qquad
 M_0=p^{e+1},\qquad R=(\Z/M_0\Z)[t_0]/(\widetilde f),
\]
where $\widetilde f$ is the monic lift of $f$ with its lower coefficients in $[0,p)$. An empty product gives $D_{\rm w}=1$. The number of tables is at most $2g$. Their sizes and the bit lengths of the weights and denominators are bounded by $\SM$, by Lemma~\ref{lemma:shells}. In particular $\log_2 M_0\le\log_2 D_{\rm w}+\log_2 p\le\SM$.

The ring $R$ is free of rank $m$ over $\Z/M_0\Z$, with residue field $k$. Every element with nonzero residue is a unit. If $ab\equiv1\bmod p$ then $b\sum_{j=0}^e(1-ab)^j$ is an inverse of $a$. Ring operations and unit inversion cost $\SM$ bit operations by ordinary polynomial arithmetic and the Euclidean algorithm in $k$.

Keep the integer signs, the indicator differences and the explicit monomial $t^E$ separate. The remaining factors in \eqref{eq:tatenet}, \eqref{eq:tatequot} and \eqref{eq:cone}, together with the external bases from \eqref{eq:normal}, are powers of units. These include $\Lambda^{-1}$ from the left side of \eqref{eq:cone}. First choose a single lift of each original unit to
\[
                         R[t]/(t^{K+1}).
\]
For example, lift every coefficient by its power-basis representatives. The constant coefficient remains invertible. Use the same lift for every redundant representation and for both sides of each signed difference. Inverse series and large powers are computed from these lifts. No elliptic curve over $R$ has to be constructed.

Let $H_{\rm can}$ denote the truncated sum with the chosen lifts, using the represented angles before digit expansion. In the first difference take the finite unpaired part of \eqref{eq:reflection}. Only terms of order at most $K$ matter on the signed support. By Lemma~\ref{lemma:finite}, the sum with cleared weights and redundant digits equals
\begin{equation}\label{eq:cleared}
                         D_{\rm w} H_{\rm can}\pmod {t^{K+1}} .
\end{equation}
This is an identity over $R$. Our goal is the reduction of $H_{\rm can}$ to $k$. In particular we never choose lifts independently for different representations of the same summand.

\subsection{Bounding the degree of the interpoland}

Let $z$ collect the scalar digits, the redundant digits, the new variables from the parity change and the top variables. Bounding each by $C\le\SM$ is possible on the full set given by the quadratic constraints alone. The powers of the unit bases are integer-valued polynomials in $z$ of total degree at most two. For example $Z_v^*$ has exponents affine in the scalar digits and its Laurent index is affine in the angle variables. Their product is quadratic. In the first difference the Laurent index is $w$.

Use the integral basis
\begin{equation}\label{eq:ibasis}
             1,\qquad z_i,\qquad \binom{z_i}{2},\qquad z_i z_j\ (i<j).
\end{equation}
The coefficients follow by finite differences at $0,e_i,2e_i,e_i+e_j$. After the parity substitution the forms are integer-valued on the entire integer lattice. Each coefficient has polynomial bit length in $n$. The number of factors in this basis is polynomial in $n$.

For a factor $V^{aP(z)}$ with $P$ from \eqref{eq:ibasis}, form $U=[V^a]_K$ and $U'=[V^{-a}]_K$ in the truncated ring, writing $[\,\cdot\,]_K$ for the representative of degree at most $K$. As ordinary polynomials over $R$ use
\begin{equation}\label{eq:positives}
                     U(t)^{P(z)+J_0} U'(t)^{J_0},\qquad
                     J_0=C^2+1,\quad C\ge1 .
\end{equation}
Both exponents are strictly positive, and their sum is at most $3J_0$. The expression agrees with the original power through degree $K$. The same representatives and shifts are used throughout this group.

For now keep each signed difference intact. On its support every summand has $0\le E\le E_*\le Y^2\SM$, by the bounds on $l,\nu,k$ and the use of $T_l$ alone in the first difference. For a computable $E_*$ sum the bounds on the absolute values of the triangular terms and the products $|\nu k|$, using the level counts of the current group. If $r_0$ is the number of shifted pairs, the ordinary sum $\widehat H(t)$ has degree less than
\begin{equation}\label{eq:nodes}
                   N=1+E_*+3Kr_0 J_0\le Y^2\SM .
\end{equation}
Equation~\eqref{eq:cleared} holds for its truncation. Neither the pairing under reflection nor the inverse relation between $U$ and $U'$ has to hold at scalar nodes.

\subsection{Evaluation, interpolation and reduction}

Take $N$ lifts to $R$ of distinct nonzero elements of $k$. They exist for all sufficiently large $n$ because $\log_2 N=o(n)$. At a node $\lambda$, the values of $U,U'$ may even be nonzero nonunits. Only their positive powers are used. If either is zero, the whole group at that node is zero. The monomial $\lambda^E$ can use negative powers because $\lambda$ is a unit. Absorb its large coefficients by \eqref{eq:ibasis} and \eqref{eq:positives} directly in $R$.

Now expand the signed differences. A point off the support cancels between the two sides at this very node, since all other data are unchanged. This is the only step at which a negative $E$ is allowed. No negative power of the formal variable $t$ occurs in $\widehat H$. Section~\ref{sec:arithmetic} evaluates the separated sums exactly in $R$.

Every node difference is a unit. Ordinary Lagrange interpolation in $R[t]$ therefore recovers $\widehat H$. Retain only its coefficients of degrees $0$ through $K$. In the power basis choose representatives in $[0,M_0)$ for their individual coordinates. By \eqref{eq:cleared} each such coordinate is divisible by $p^e$. Divide these integers by $p^e$, reduce modulo $p$, and multiply by $(D'\bmod p)^{-1}$. This is well defined because changing the representative by $M_0$ changes the quotient by $p$. In this way we recover exactly $H_{\rm can}\bmod p$, without an inverse of $p$ in any ring.

Perform this recovery for each group with its own $D_{\rm w}$. Sum in $k[t]/(t^{K+1})$, substitute $t(S)$, and multiply by the branch factor \eqref{eq:branch}. Summing over branches gives $G(S)$ modulo $S^{K+1}$. By \eqref{eq:K} its degree is at most $K$, so we have the full polynomial. Evaluate at $1$ and divide by $D(1)^{e_0}$. This recovers the full sum \eqref{eq:normal} with its own $K$ and $e_0$. Finally add the recovered sums for the query in $k$.

\begin{example}[Why the division is late]\label{example:lift}
Take the weights in Example~\ref{example:weights} at $p=3$. A level has integer weights $3,-45,1$ after multiplication by three. A single level requires modulus $9$ and two levels can use modulus $27$. For the zero label at one level the sum of the cleared weights is $3$. Every nonzero label gives $-45+48=3$ as well.

Even if a polynomial is divisible by three modulo $t^{K+1}$, its individual node values need not be divisible by three. In $(\Z/9\Z)[t]$, $3+t^{K+1}$ at $t=1$ gives $4$. Likewise lifting two copies of the same unit independently can change the answer. Modulo four the two lifts $1,3$ of the same residue have sum zero, whereas two copies of $1$ have sum two. After division by two the residues differ. These examples explain the shared lifts and the order of reconstruction.
\end{example}

%% file: arithmetic.tex
\section{From a scalar value to Gaussian sums}\label{sec:arithmetic}

\subsection{Integer reconstruction}

Fix a separated sum at one unit node of Section~\ref{sec:lifting}. All powers are nonnegative and their total exponent is bounded by an explicit $W\le\SM$. For instance use $3J_0$ times the total number of pairs in \eqref{eq:positives}, including those from $\lambda^E$. Write $s$ for the number of integer variables and $h$ for the number of quadratic restrictions. Use the scalar sphere, the low-level tables with cleared weights, and the top ball. All remain in force on both sides of a signed difference.

Represent each remaining nonzero base as a polynomial of degree $<m$ over $\Z$ in an indeterminate $X$, using coordinates in $[0,M_0)$. This also works for a nonunit of $R$. Use the same representatives for the scalar integer weights modulo $M_0$ and keep the signs separate. The sum of these ordinary polynomial products is a polynomial $Z$ satisfying
\[
 \deg Z\le D_Z=(m-1)W,\qquad
 \|Z\|_1\le U_Z=(2C+1)^s M_0^h(mM_0)^W.
\]
The base coefficient norm is at most $mM_0$, and at most $(2C+1)^s$ tuples can contribute. Both $D_Z$ and the bit length of $U_Z$ are at most $\SM$. Reducing the recovered coefficients modulo $M_0$ and then modulo $\widetilde f$ gives the exact separated sum in $R$.

Use odd auxiliary primes $\ell>D_Z+\sum_j\deg V_j+2$, where $V_j$ now range over the polynomial representatives of bases at this node. Skip primes killing an entire $V_j$. A bound $b_0$ on the number skipped is the bit length of the product of the absolute values of one nonzero coefficient from each $V_j$. Take primes until their product exceeds $2U_Z$. At each prime, at least $D_Z+1$ field elements avoid all roots of these polynomials, so interpolation and signed CRT suffice.

For a deterministic size bound, let $T$ be the sum of the prime threshold, $b_0$, the bit length of $2U_Z$ and four. Trial division up to $J=16T^2$ suffices. Indeed
\[
                 2^J/(J+1)\le\binom J{J/2}\le J^{\pi(J)},
\]
where $\pi(J)$ counts primes, since the multiplicity at each prime $l$ in the middle binomial coefficient is at most $\lfloor\log_l J\rfloor$. These inequalities and $\log_2 J\le4T$ give $\pi(J)\ge2T$. Hence all primes, the total number of auxiliary interpolation points, and the cost of the arithmetic apart from the sums are bounded by $\SM$.

At an auxiliary point find a primitive root $\rho$ of $\F_\ell$ and the table of its powers by enumeration. Taking the table indices of the nonzero base values combines all their exponents into an integer-valued quadratic $P(z)$. For a cleared weight at level $i$ use the table entry
\[
    a_{i,j}=\big((D_i c_{i,j})\bmod M_0\big)\bmod\ell ,
\]
where $D_i$ is the denominator for that level. This includes negative weights. The remaining sign $(-1)^{\sigma(z)}$ has integral affine exponent, the sum of the theta indices $l$, the indices $\nu$ and the number of negative choices when expanding the differences. Keep it as an integer sign even in characteristic two. It contributes $(\ell-1)\sigma(z)/2$ to $P(z)$. In particular $\binom{z_i}{2}$ is formed as an integer before reduction modulo the even number $\ell-1$. Let $f_j$ be the least nonnegative representative of $\rho^j\bmod\ell$. We must recover the integer
\begin{equation}\label{eq:integer}
 \sum_{z\in\Z^s} f_{P(z)\bmod(\ell-1)}
       \prod_{\nu}\ind_{I_\nu}(p_\nu(z))
       \prod_{i=1}^{h} a_{i,J_i(z)}\ind_{J_i(z)\le m_i}.
\end{equation}
The $p_\nu$ are integral affine and the $I_\nu$ are integer intervals. Read a weight beyond its table as zero. The scalar sphere uses a point mass, the top ball uses constant one and the cleared weights use their chosen representatives reduced modulo $\ell$. All entries are in $[0,\ell)$. The answer has at most $\log_2((2C+1)^s\ell^{h+1})+1$ bits. An approximation within $1/4$ suffices to round and then reduce modulo $\ell$. The modulus $M_0$ and entire weight tables may occupy $\SM$ bits. After scanning the tables separately, only rational phase and Gaussian data, affine constraints and precision requests of polynomial bit length in $n$ pass to a single interval sum.

\subsection{Damped congruences for multiple constraints}

We give the precision details in a slightly more general form to allow a second use in Section~\ref{sec:windows}. Suppose $J_i$ are nonnegative on real space and integer-valued on the integer lattice. They are quadratic or of lower degree. Allow rational weights of either sign with $|a_{i,j}|\le A_*$, $A_*\ge1$. Put
\[
              V=\sum_{i=1}^h J_i/(m_i+1).
\]
Allow an initial Gaussian $\exp(-\pi G_0)$ and a rational quadratic phase $\ee(Q)$. Suppose the quadratic part of $G_0+V/2$ is positive definite and
\begin{equation}\label{eq:mass}
             \sum_{z\in\Z^s}e^{-\pi(G_0(z)+V(z)/2)}\le B_* .
\end{equation}
For \eqref{eq:integer} take $G_0=0$ and $A_*=\ell$. This last choice uses the reduction of each individual table entry modulo $M_0$ and then modulo $\ell$ before the transform. Positive definiteness follows from the squared norms $R_j$ of all low digits, the scalar sphere and top ball, and invertibility of the parity substitution over $\R$. If the real minimum in \eqref{eq:mass} is at least $-\delta$ for $\delta\ge0$, take
\[
 B_*=2^{5\lceil\delta\rceil}(1+\lceil\sqrt U\rceil)^s,
\]
where $U\ge1$ bounds the largest absolute row sum of the inverse quadratic matrix. Complete the square and bound a translated one-dimensional Gaussian sum by one plus the integral. Rational elimination and determinant bounds show that $\log_2 B_*$ is polynomial in $n$ in our applications. Zero-dimensional sums are direct.

For now omit $f$ and let the target absolute error be $2^{-P_0}$. For $h>0$ set
\[
 P_f=P_0+\lceil\log_2 B_*\rceil+h\lceil\log_2 A_*\rceil+12,\qquad
 L_i'=8h(m_i+1).
\]
Replace the $i$th table by
\begin{equation}\label{eq:filter}
 e^{-\pi P_f J_i/(m_i+1)}\sum_{j=0}^{m_i}
 a_{i,j}e^{\pi P_f j/(m_i+1)}\ind_{J_i\equiv j\bmod L_i'} .
\end{equation}
Inside the constraints this is exact. Elsewhere a nonzero product requires $V\ge8h$. At most one entry per axis contributes, so the total extra absolute mass is bounded by
\[
 B_*A_*^h\exp(\pi P_f h-4\pi P_f h)<2^{-P_0-5}.
\]
For $h=0$ we omit this operation. This choice puts the precision in the damping and keeps the periods independent of it.

Finite Fourier inversion replaces the congruences by quadratic phases $b_iJ_i/L_i'$ and outer factors
\[
        \frac{1}{L_i'}\sum_{j=0}^{m_i}
        a_{i,j} e^{\pi P_f j/(m_i+1)}\ee(-b_i j/L_i').
\]
The sum of absolute values of the product weights is at most
$W_f=\prod_i[(m_i+1)2^{5P_f}A_*]$. There are $N_f=\prod_i L_i'$ choices. When $f$ is present expand it first by finite Fourier inversion of period $\ell-1$, giving phases $bP/(\ell-1)$ and total absolute weight at most $\ell^2$. Take $P_0=8+2\lceil\log_2\ell\rceil$ for each such frequency. The new Gaussian has exponent $G=G_0+P_f V$ and total mass at most $B_*$. For clarity, take $B_*\ge1$ and approximate the combined coefficient and the remaining sum for each tuple to absolute error
\[
        \eta=\frac{2^{-P_0-8}}{N_f(1+B_*)(1+W_f)} .
\]
For $h>0$ it suffices to approximate each table factor within $\theta=\eta/(4hW_f)$. Each exact factor is bounded by its contribution to $W_f$, a number at least one. The product error is at most $W_f((1+\theta)^h-1)\le\eta/2$. Compute each weighted term by argument reduction and Taylor series, then round to a common dyadic grid to total error $\theta/2$ per term. Sum exactly before dividing by $L_i'$ and rounding to $\theta/2$ again. This suffices since $m_i+1\le L_i'$. More explicitly, reduce phases modulo one and write an exponential argument as $w=\pi(\gamma+2\ii\alpha)$ with $0\le\gamma\le P_f$ and $|\alpha|\le1$. To multiply by a weight of modulus at most $A_*$ use
\[
 q_*=\lceil\log_2(1/\theta)\rceil+\lceil\log_2 A_*\rceil+
      5P_f+\lceil\log_2(P_f+2)\rceil+16
\]
bits for $\pi$. This perturbs $w$ by at most $(P_f+2)2^{-q_*}$. Along the perturbation the derivative of the exponential has modulus at most $2^{5P_f+2}$. For the resulting rational complex argument $\widehat w$, take Taylor terms through degree $j-1$ with $j\ge\max(6|\widehat w|,q_*)$. The integral remainder on the segment has modulus at most $2^{5P_f+2}|\widehat w|^j/j!\le2^{5P_f+2-j}$. These bounds leave room to round each weighted term with total error at most $\theta/2$. All requested precisions are polynomial in $n$. Ceilings in precision budgets can always use integer upper bounds obtained from binary lengths.

Use common dyadic denominators for the products and sums over frequency tuples. The error is bounded by $N_f\eta(B_*+W_f+1)\le2^{-P_0-8}$, apart from the already bounded mass outside the constraints. For the additional transform of $f$ compute each of its $\ell-1$ coefficients within $2^{-P_0-8}/[(\ell+1)(1+B_*W_f)]$. Each inner result has magnitude at most $B_*W_f+1$ after the preceding approximation. The sum of the absolute outer weights is at most $\ell^2$, so the propagated error including final dyadic rounding to $2^{-P_0-4}$ is less than $1/4$. Increasing the number of integer bits by the logarithm of the number of summands suffices for the accumulators. The cost of forming one frequency coefficient uses the sum of the table lengths. Their Cartesian product occurs only in the frequency count.

\begin{proposition}\label{proposition:frequencies}
For each scalar node the number of calls, including auxiliary primes and interpolation, is at most $\SM Y^4$. Each is a sum
\begin{equation}\label{eq:window}
 \sum_{z\in\Z^s} e^{-\pi G(z)}\ee(Q(z))
      \prod_{i=1}^{d'}\ind_{[a_i,a_i+L_i)}(p_i(z))
\end{equation}
with $s=O(\sqrt n)$, $d'\le d$, $\log_2(2\max_i L_i)=O(X_n)$ for nonempty lists, and rational quadratic data of polynomial bit length. The quadratic part of $G$ is positive definite. The required absolute precision in bits, the negative part of the real minimum and the logarithm of a mass bound are polynomial in $n$.
\end{proposition}
\begin{proof}
There are at most $2g$ low levels with $m_i+1\le B^2 n^{O(1)}$. The scalar and top constraints have $m_i+1\le\SM$. The number of tables $h$ is at most $2g+2$. Since $g=O(\sqrt{\log n})$, we have $(8h)^h n^{O(g)}\le\SM$. Thus $N_f\le\SM(B^2 n^{O(1)})^{2g}\le\SM Y^4$. All remaining loops and the work of forming the data of any one call cost $\SM$. The support and interval bounds follow from Lemma~\ref{lemma:finite}. Only the current frequency tuple is needed.
\end{proof}

%% file: windows.tex
\section{Joint evaluation of affine intervals}\label{sec:windows}

\begin{theorem}\label{theorem:windows}
In \eqref{eq:window} write $d$ for the number of intervals, $L\ge1$ for an upper bound on their lengths and $s$ for the lattice dimension. Take integer half-open intervals, discarding an empty term immediately. Assume $G,Q$ are rational of degree at most two, the quadratic part of $G$ is positive definite and the $p_i$ are integral affine. Suppose
\[
 \min_{\R^s}G\ge-b,\qquad \sum_{z\in\Z^s}e^{-\pi G(z)}\le2^b .
\]
If the input length and the nonnegative integers $M,b$ are polynomial in $n$, the sum can be evaluated to absolute error $2^{-M}$ in bit time
\[
 2^{O(s+d\log\log(n+4))}
 (1+\log_2(2L)+\log_2(n+2))^d n^{O(1)}
\]
and $2^{O(s+d\log\log(n+4))}n^{O(1)}$ working bits. The affine functions may be dependent.
\end{theorem}

The only lattice routine used is Theorem~\ref{theorem:gaussian} of Appendix~\ref{app:gaussian}. In $r$ integer variables it evaluates an unrestricted positive definite Gaussian with rational quadratic phase in time and space $2^{O(r)}$ times a polynomial in the data length, precision and a bound on the negative part of the real minimum.

\subsection{Short boxes in additional variables}

\begin{lemma}\label{lemma:short}
Let $x\in\Z^m$ range over a box with integer half-open endpoints of absolute value at most $B_0=n^{O(1)}$, $B_0\ge1$. The sum
\[
 \sum_{x\ \mathrm{in\ box}}\ \sum_{z\in\Z^s}
   e^{-\pi(G_0(z)+G_1(x))}\ee(Q_0(z,x))
\]
can be computed in $2^{O(s+m\log\log(n+4))}n^{O(1)}$ time and space under the same data and precision assumptions. Here $G_0$ satisfies the hypotheses on $G$, $G_1$ is a sum of nonnegatively weighted affine squares and $Q_0$ is an arbitrary rational quadratic.
\end{lemma}
\begin{proof}
If $m=0$ use the unrestricted routine. Otherwise retain the ball $\|x\|^2\le mB_0^2$ and write each interval as a difference of translates of $H(y)=\ind_{y\ge0}$. The $2^m$ terms begin with a vector of affine arguments $y$ satisfying
\begin{equation}\label{eq:jointball}
                    \|y\|^2\le m W^2,\qquad W=2B_0.
\end{equation}
At one step take the least even $A\ge W^{1/5}$ and $T=A^2+1$. Thus $W^{2/5}\le T\le10W^{2/5}$. By Lemma~\ref{lemma:shells}, with $H_T=\lfloor m(4T)^2/12\rfloor$, insert
\[
  1=\sum_{\substack{w,v\in\Z^m\\ R\le H_T}}c_R,\qquad
  r=y-Tw-Av,\qquad R=\|r\|^2+\|v\|^2 .
\]
Each admissible residue representation uniquely determines $w$. Put $e=r+Av$. Then
\begin{equation}\label{eq:shortbounds}
 \|e\|^2\le TR\le \tfrac43 mT^3,\qquad
 \|w\|^2\le 2m W^2/T^2+\tfrac83 mT.
\end{equation}
Expand
\[
 \prod_i H(y_i)
 =\sum_{I\subseteq\{1,\ldots,m\}}
       \prod_{i\notin I}H(w_i)\prod_{i\in I}(H(y_i)-H(w_i)).
\]
When a difference is nonzero, $|y_i|\le |y_i-Tw_i|$. Before separating the differences impose the single additional constraint
$\sum_{i\in I}y_i^2\le T H_T$.
Now expand them. Each of the at most $3^m$ terms has $m$ new half-line arguments $y'_i$, each equal to $w_i$ or, for $i\in I$, possibly $y_i$. In every term, including at points that cancel,
\[
 \|y'\|^2\le T H_T+\|w\|^2<1400mW^{6/5}.
\]
Thus \eqref{eq:jointball} holds again with $W'=\lceil40 W^{3/5}\rceil$. Keeping the square norm of the whole vector avoids a dimension factor per step.

Take the first $\ell$ with $(3/5)^\ell\lceil\log_2(2B_0)\rceil\le1$. Then $\ell=O(\log\log(n+4))$ and $W_\ell\le2\cdot41^{5/2}$, since $W'\le41 W^{3/5}$. All rounded powers here can be computed by integer comparisons. Enumerate $u\in\Z_{\ge0}^m$ of norm at most $\sqrt m W_\ell$ and impose $\|y^{(\ell)}-u\|^2\le0$ for each term. There are at most
\[
 e^{\pi m}\sum_{u\in\Z^m}e^{-\pi\|u\|^2/W_\ell^2}
                  \le [e^\pi(1+W_\ell)]^m
\]
choices. Enumerate by residual squared radius, since every feasible prefix extends by zeros.

Each path has at most $h=2\ell+2$ constraints. In the short variables $x$ and all new $v,w$, the quadratic part of $V$ in \eqref{eq:filter} is positive definite. A common null direction vanishes on $x$ by the initial ball. At each step the summands of $R$ force the new $v$ and then $w$ to vanish in the direction. Together with $G_0$ this gives \eqref{eq:mass}, with polynomial logarithm by the inverse matrix bound. All coefficients and all rational weights have polynomial bit length by the explicit recurrence and Lemma~\ref{lemma:shells}. This argument does not require positive weights.

Apply \eqref{eq:filter} to all constraints simultaneously. Since $\sum_{j<\ell}\log_2(2W_j)=O(\log_2(2B_0)+\ell)$, the product of periods is bounded by
\[
 (2B_0)^{O(1)}(2hm)^{O(\ell+1)}
          \le n^{O(1)}2^{O(m\log\log(n+4))}.
\]
Indeed, aside from the first and last constraints each step contributes upper bounds $1+4mT^2/3$ and $1+4mT^3/3$ for the two table lengths. The number of paths is $2^{O(m(\ell+1))}$. For example, $N_p=(2\cdot3^\ell\lceil24(1+W_\ell)\rceil)^m$ bounds the number of paths including final vectors. Take $P_0=M+\lceil\log_2 N_p\rceil+4$ on each path in \eqref{eq:filter}, with the rational weight bound including all cleared or uncleared entries used there. Sum rounded dyadics at the same precision. This leaves room for a final rounding at error $2^{-M-2}$. All that remains for one frequency is the unrestricted routine on $s+m+2m\ell$ variables. Generate paths and frequencies in sequence. This proves the lemma.
\end{proof}

\subsection{Dyadic scales and a shared damping parameter}

We prove Theorem~\ref{theorem:windows}. Take $d\ge1$ since $d=0$ is immediate. Put
\[
 \Phi(x)=\int_{-\infty}^x e^{-\pi v^2}\,dv,\qquad F(x)=\Phi(x)-1/2 .
\]
For interval $i$ with left endpoint $a_i$ let $\beta=a_i-1/2$ and
$E_\sigma(u)=\Phi((u-\beta)/\sigma)-\Phi((u-\beta-L_i)/\sigma)$.
Set $T_0=M+b+d+32$ and choose the least power of two $A_0$ with $A_0^2\ge4T_0$. With $\sigma_j=L_i/2^j$ and $J_i=\lceil\log_2(2A_0 L_i)\rceil$, the error of the last smoothed interval at any integer is at most $e^{-\pi A_0^2}<2^{-4T_0}$. The combined error is at most $d2^{b-4T_0}$ since each smoothed indicator lies in $[0,1]$.

Use $E_{\sigma_0}+\sum_{j=1}^{J_i}(E_{\sigma_j}-E_{2\sigma_j})$ and separate the two endpoints at the finer scales. Up to sign each factor becomes
\[
 f_i(x_i)=F(x_i)-F(y_i),\qquad
 x_i=(p_i(z)-e_i)/\sigma_j,\qquad
 y_i=x_i-1\quad\text{or}\quad x_i/2 ,
\]
where $e_i$ is a chosen half-integer endpoint. The number of groups is
\begin{equation}\label{eq:scales}
 N_G=\prod_i(1+2J_i)
     \le [O(1+\log_2(2L)+\log_2(n+2))]^d.
\end{equation}
Both types satisfy $|f_i(x)|\le2^5 e^{-\pi x^2/4}$. Use $(x-v)^2\ge x^2/2-1$ for $0\le v\le1$ in the first type and the Gaussian tail in the second.

Fix a group and insert a single complex parameter
\[
 H(\epsilon)=\sum_z e^{-\pi G(z)}\ee(Q(z))
                       \prod_i e^{-\pi\epsilon x_i^2}f_i(x_i).
\]
It is analytic for $\Re\epsilon>-1/8$ with absolute value at most $2^{b+5d}$ by uniform absolute convergence. We need $H(0)$. Set
\[
 \Lambda_0=M+b+5d+\lceil\log_2 N_G\rceil+32,\quad
 l_0=1024\Lambda_0,\quad
 \epsilon_j=2+\frac{j}{64l_0}\quad(0\le j\le l_0).
\]
Extrapolate to zero using Lagrange interpolation. In the Cauchy remainder on the circle about $2$ of radius $2+1/16$, the ratio of the distance from zero to a node to the distance from the contour to that node is at most $129/131$. Thus the error is at most
\[
 33\cdot 2^{b+5d}(129/131)^{l_0+1}<2^{-10\Lambda_0}.
\]
The sum of absolute weights is at most $(258l_0)^{l_0}/l_0!<2^{10l_0}$ by the factorial denominators. Compute these rational weights exactly. Accuracy $2^{-P}$ with $P=16l_0$ at each node gives propagation error at most $2^{-6l_0}$. This extrapolation applies to the combined endpoint differences in $H$.

\subsection{Half-integer frequencies}

Fix $2\le\epsilon\le2+1/64$. Put $R=P+b+20d+32$, $D=8R$, $J=DR$ and $r_j=2j+1$. Use
\begin{equation}\label{eq:halfgrid}
 \mathcal F(x,y)=\sum_{j=-J}^{J-1}
       e^{-\pi r_j^2/(4D^2)}
       \frac{\ee(r_j x/(2D))-\ee(r_j y/(2D))}{\pi\ii r_j}.
\end{equation}
For either relation between $x$ and $y$, uniformly on the real axis,
\begin{equation}\label{eq:griderror}
 e^{-\pi\epsilon x^2}\left|\mathcal F(x,y)-F(x)+F(y)\right|<2^{-2R}.
\end{equation}
In fact Poisson summation gives
\[
 \frac1D\sum_{j\in\Z}e^{-\pi(j+1/2)^2/D^2}\ee((j+1/2)u/D)
        =\sum_{k\in\Z}(-1)^k e^{-\pi(u-kD)^2}.
\]
On $|u|\le2R$ the terms on the right with $k\ne0$ have total absolute value at most $4e^{-\pi(D-2R)^2}$. On the left the omitted tail is at most
$2e^{-\pi R^2}/D+2\int_R^\infty e^{-\pi v^2}\,dv\le4e^{-\pi R^2}$.
For $|x|\le R$, integration from $y$ to $x$ gives \eqref{eq:halfgrid} with error at most $32R e^{-\pi R^2}$. Outside this range use $(4J+1)e^{-2\pi R^2}$. Both bounds imply \eqref{eq:griderror}. The damped approximants have modulus at most two, so the product replacement costs less than $d2^{b+d-2R}<2^{-P-6}$.

\subsection{Removing every reciprocal in one interpolation}

Enumerating the frequency vectors would cost $(2J)^d$. Keep the $j_i$ as lattice variables. Replace $1/(\pi\ii r)$ in every factor by
\[
 A(t,r)=\frac{t}{\ee(rt/2)-1},\qquad A(0,r)=1/(\pi\ii r).
\]
Call the combined sum $\mathcal H(t)$. Use
\begin{align*}
 B_2&=2^b(8J)^d,& l_1&=8(P+\lceil\log_2 B_2\rceil+32),\\
 A_1&=64J+4l_1,& P_j&=A_1+j,\qquad t_j=1/P_j\quad(0\le j\le l_1).
\end{align*}
On the closed disk of center $1/A_1$ and radius $2/A_1$ we have $|\pi\ii r t|\le6\pi J/A_1<1/3$. From $|e^w-1-w|\le |w|^2e^{|w|}/2$ it follows that $A$ is analytic there after removal of the singularity at zero and $|A|\le2/(\pi|r|)\le1$. Thus $|\mathcal H|\le B_2$. The nodes lie within $1/(5A_1)$ of the center. The Cauchy interpolation bound at zero is $2B_2(5/9)^{l_1+1}<2^{-P-6}$. The weights and a bound for their absolute sum are
\[
 \omega_j=\frac{(-1)^{l_1-j}P_j^{l_1}}{j!(l_1-j)!},\qquad
 W_2=[2(A_1+l_1)]^{l_1}.
\]
All precisions, including $\lceil\log_2 W_2\rceil$, are polynomial.

For $P'=P_j$ the ratio in the following geometric sum has $P'$th power $-1$, since $r$ is odd of either sign. Hence
\begin{equation}\label{eq:recip}
          A(1/P',r)=-\frac{1}{2P'}\sum_{k=0}^{P'-1}\ee(rk/(2P')).
\end{equation}
For each choice of $X_i=x_i$ or $y_i$ in the endpoint differences we now have, up to sign and $(2P')^{-d}$,
\begin{equation}\label{eq:shortbox}
\begin{aligned}
 \sum_{\substack{z\in\Z^s\\-J\le j_i<J,\ 0\le k_i<P'}}
 &\exp\left(-\pi\left[G(z)+\epsilon\sum_i x_i(z)^2+
                         \sum_i\frac{(2j_i+1)^2}{4D^2}\right]\right)\\
 &\ \cdot\ee\left(Q(z)+\sum_i\frac{(2j_i+1)X_i(z)}{2D}
                   +\sum_i\frac{(2j_i+1)k_i}{2P'}\right).
\end{aligned}
\end{equation}
The phase is quadratic. The extra $2d$ variables have polynomially bounded endpoints. Lemma~\ref{lemma:short} applies, using $G+\epsilon\sum_i x_i^2$ on $z$. The outer coefficients for the endpoint choices have absolute sum $2^d/(2P')^d\le1$. Request error $2^{-P-12-\lceil\log_2 W_2\rceil}$ in \eqref{eq:shortbox}. After extrapolating in $t$ the resulting error is at most $2^{-P-12}$. Exact rational arithmetic on the polynomial number of interpolation weights, with dyadic rounding of the inner sums, suffices.

Together these bounds give $2^{-P}$ accuracy for each $H(\epsilon_j)$. Extrapolate in $\epsilon$ and sum over the groups. The two sets of interpolation nodes and weights and all powers $(2P')^d$ are common to all groups. A common denominator can be obtained by multiplying polynomially many denominators of polynomial bit length, using a common dyadic grid for the inner approximations. The accumulator needs at most $\lceil\log_2 N_G\rceil$ further integer bits. The total error, allowing $2^{-M-2}$ for final rounding, is bounded by
\[
 d2^{b-4T_0}+N_G(2^{-10\Lambda_0}+2^{-6l_0})+2^{-M-2}<2^{-M}.
\]
There are polynomially many shared interpolation nodes per group and $2^d$ endpoint choices. The scales, paths and frequencies are enumerated sequentially, keeping a single path, the running totals and the workspace of one unrestricted sum. Combining \eqref{eq:scales} with Lemma~\ref{lemma:short} proves Theorem~\ref{theorem:windows}.\hfill$\square$

%% file: cost.tex
\section{A single head and two work regions}\label{sec:cost}

An interpolation node is used in two different ways. First the machine reads long polynomials to form their values at the node. Then it sums functions of those values over many frequencies. We isolate the data needed by the second calculation. This allows us to charge for travel to the coefficient arrays only during the first calculation and on returning the result.

\subsection{The schedule and the long arrays}

Call a record short if it occupies at most $\SM$ bits, including its address and length. A record operation reads or writes a bounded number of such records and performs at most polynomial work in their lengths. A degree-$K$ series occupies $K+1$ coefficient records. We count operations before charging for access to a record. The bounds use a fixed number of factors of type $\SM$.

For a query, fix one entire sum of the form \eqref{eq:normal}, one branch of \eqref{eq:branch} and one choice of differences in \eqref{eq:slope}. Call this a group. The digit vector $x$ remains a summation variable. Inside this group use the following order.
\begin{enumerate}
 \item Form the truncated unit powers $U,U'$ of \eqref{eq:positives} and retain their coefficient arrays. Choose the interpolation nodes in \eqref{eq:nodes}.
 \item For one node $\lambda$, evaluate the arrays there, prepare the data in Lemma~\ref{lem:nodeinput}, and run the local calculation of Lemma~\ref{lem:nodework}. Store its single answer $\widehat H(\lambda)$. Repeat for the other nodes.
 \item Interpolate over $R$ only after the node values are available. Recover the low coefficients in $k$, then accumulate group and branch contributions in the order of Section~\ref{sec:lifting}.
\end{enumerate}
The same node in two groups counts as two calls. The branch multiplier \eqref{eq:branch} remains with the outer calculation.

\begin{lemma}\label{lem:arrays}
The number of node calls, including all search queries, is at most $\SM Y^2$. Outside the local calculations at most $\SM Y^8$ record operations suffice. All retained arrays and outer data occupy at most $\SM Y^2$ bits.
\end{lemma}
\begin{proof}
The small-order scan, all centers and squared lengths, digit recovery, chain summands, branch choices and slope partitions together contribute a factor at most $\SM$. Indeed $B\le\SM$, the point list has length $O(\sqrt n)$, and $d\log(2g+4)=O(\sqrt n)$. During digit recovery we try all possible values of the next digit and continue along a single nonzero subsum. Thus only one path of further searches is needed per nonzero sum. Point counting, primary reduction and the fixed column calculations take polynomial bit time. To prepare each group, construct at most $2g$ nonempty weight tables by Lemma~\ref{lemma:shells}. Computing their common denominators, multiplying them, finding the $p$-adic valuation by repeated division and constructing $M_0$ take at most $\SM$ bit operations in total. Each group has $N\le\SM Y^2$ nodes by \eqref{eq:nodes}.

\head{Truncated series}
For one group $K\le\SM Y^2$. Ordinary convolution and coefficient recursion give addition, multiplication and inversion of unit series through degree $K$ in $O(K^2)$ coefficient operations and $O(K)$ records. Repeated squaring handles signed integer powers with polynomially many exponent bits. Horner composition with zero constant term takes $O(K^3)$ operations and $O(K)$ records. These bounds apply also to the lifted units over $R$.

The five implicit series in Section~\ref{sec:tate} can be found one coefficient at a time. At order $j$ set the new coefficients to zero, recompute the residual through degree $j$ and use the constant Jacobian to correct them. The initial derivatives for the point parameters similarly solve the remaining scalar equations. The series \eqref{eq:tatex} and \eqref{eq:tatey} need at most $\sum_{u=1}^K\lfloor K/u\rfloor=O(K\log(2K))$ pairs. At each pair a bounded number of truncated powers suffices, as $U$ and $1-U$ are units. For a fixed theta base there are only $O(1+\sqrt K)$ triangular indices. The invariant series and $\Lambda$ have the same or smaller cost. Thus even recomputing the residual from scratch at all $K$ orders costs at most $\SM K^4$ operations. Accumulate one term at a time and reuse the power buffers, for $\SM K$ bits. The reversion of $t(S)$, the branch projection and the fixed powers in \eqref{eq:positives} fit these bounds as well. The variable angles in \eqref{eq:cone} are described by quadratic expressions and constraints. We never form an array indexed by all their values.

\head{Evaluation and interpolation}
Enumerate distinct nonzero residues and lift them. Evaluating all the fixed representative polynomials at all the nodes by Horner's rule costs at most $\SM NK$ operations. Copying the short data for each node and storing its result costs at most $\SM N$ operations, as shown next. Ordinary Lagrange interpolation, forming each basis polynomial afresh by multiplication by linear factors, needs $O(N^3)$ ring operations and $O(N)$ records. Dividing the low coefficients as in Section~\ref{sec:lifting} costs at most $\SM K$ operations. In particular the long part of the algorithm has at most
\[
              \SM\big(K^4+NK+N^3+K+N\big)\le\SM Y^8
\]
operations, with $K,N$ replaced by their largest bounds over groups. The live arrays occupy at most $\SM(K+N)$ bits. This includes the accumulated low coefficients and room for the final composition.
\end{proof}

\subsection{Exactly what crosses the origin}

\begin{lemma}[Data for one node]\label{lem:nodeinput}
For a fixed group and node $\lambda$, a copy of at most $\SM$ bits suffices to determine $\widehat H(\lambda)$ without access to any series coefficient, any other node, or the partially interpolated answer. The return value is a single element of $R$.
\end{lemma}

\begin{proof}
Use the following data. All indices and loop bounds in this description are supplied by value.
\begin{enumerate}
 \item The ring parameters $p,m,M_0,\widetilde f$, the node $\lambda$, and the two values $U(\lambda),U'(\lambda)$ for every shifted pair in \eqref{eq:positives}. Both representatives are evaluated separately. In particular $U'(\lambda)$ is not computed by inverting $U(\lambda)$.
 \item The shift $J_0$, the bound $C$, the coefficient lists in the basis \eqref{eq:ibasis}, the exponent $E$, and the affine signs and interval tests for the chosen differences. The signs include the choice of side when a difference is expanded.
 \item The quadratic forms $J_i$, integer bounds $m_i$ and their separate tables of cleared weights reduced modulo $M_0$. A point mass or a constant table may instead be specified by its parameters.
\end{enumerate}
There are polynomially many unit powers. Each value in $R$ uses $O(m\log(2M_0))\le\SM$ bits. In particular the potentially large $p$-adic precision is allowed here. The number of integer variables is $s=O(\sqrt n)$. Each quadratic has at most $\binom{s+2}{2}$ coefficients and their bit lengths are polynomial in $n$. The angle and affine test bounds involve powers of $B$ through $2g$ and polynomial expressions in $K$ and short bounds. Their binary lengths are polynomial in $n$ as well. There are at most $2g+2$ tables. The low tables have lengths at most $B^2n^{O(1)}$ each, and each of the other lengths is at most $\SM$. Storing them separately costs the sum of their lengths times the bit cost of an entry.

To verify sufficiency, write $E(z)=\sum_j e_j P_j(z)$ in \eqref{eq:ibasis}. Form $\lambda^{e_j}$ and $\lambda^{-e_j}$ from the copy of $\lambda$ and apply the same shift. This is possible since $\lambda$ is a unit. After expanding the differences, set a summand to zero before evaluating any powers if some $J_i(z)>m_i$. On the remaining finite set $|z_i|\le C$, and each side uses terms of the form
\begin{equation}\label{eq:localterm}
  (-1)^{\sigma(z)}
  \prod_i a_{i,J_i(z)}
  \prod_\nu\ind_{I_\nu}(p_\nu(z))
  \prod_j b_j^{P_j(z)+J_0}(b'_j)^{J_0}.
\end{equation}
Here $b_j,b'_j$ are either the supplied representative values or the powers of $\lambda$ just formed. The weight $a_{i,j}$ denotes the integer representative in $[0,M_0)$, acting on $R$ by scalar multiplication. Section~\ref{sec:arithmetic} reduces this integer modulo each auxiliary prime. The two sides of each difference share the values and shifts. On the finite set all shifted exponents are strictly positive, so even zero bases and nonunits are allowed. The later extension off this set in \eqref{eq:filter} uses quadratic phases after passing to nonzero auxiliary values.

Equation~\eqref{eq:localterm} is a description of the sum. It supplies all data for Section~\ref{sec:arithmetic} without listing the summands. That section performs the auxiliary interpolation and CRT on the copy. Adding the signed sides in $R$ gives exactly $\widehat H(\lambda)$, before the division of Section~\ref{sec:lifting}. No further information from the group is needed.
\end{proof}

\head{Why the two values travel together}
Take $R=\Z/9\Z$, $K=2$, $U(t)=1+2t$ and $U'(t)=1-2t+4t^2$. Their product is $1$ modulo $t^3$. Nevertheless at $\lambda=2$ their values are $5$ and $4$, whereas $5^{-1}=2$ in $R$. At $\lambda=1$ both values are the nonunit $3$. This local example only concerns the evaluation of the representatives. It requires no full set of interpolation nodes.

\subsection{Time and live data inside the node calculation}

\begin{lemma}\label{lem:nodework}
Starting with the data of Lemma~\ref{lem:nodeinput}, the entire evaluation of one node uses at most $\SM Y^4 n^{d/2}$ short-record operations. The simultaneously live data, including all suspended loops, occupy at most $\SM$ bits.
\end{lemma}

\begin{proof}
We give the bounds from the outermost numerical loop inwards. There are at most $2^d\le\SM$ choices of signs, processed in succession.

\head{Exact outer arithmetic}
The positive shift gives $W\le3J_0 r$ where $r$ counts all pairs, including those for $E$. Thus $D_Z$ and $\log_2(2U_Z)$ of Section~\ref{sec:arithmetic} are at most $\SM$. The auxiliary primes and their number are bounded by $\SM$. At any one prime, primitive roots, power tables and the interpolation data in the variable $X$ fit in $\SM$ bits. Stop CRT as soon as the product exceeds $2U_Z$. With $\ell_{\max}$ the largest prime tried, the CRT registers for all coefficients together have length at most
\[
     O\big((D_Z+1)(\log_2(2U_Z)+\log_2\ell_{\max}+1)\big)\le\SM .
\]
This includes the integer lifts needed at that node. The work for this arithmetic outside the sums is at most $\SM$.

\head{Fourier coefficients and sums}
At the auxiliary point the weights have been reduced again, so we use $A_*=\ell$ in \eqref{eq:filter}. Compute the individual table factors for the current frequency by separate scans. The product of the periods controls the number of iterations, not the length of a stored array. A mixed-radix counter uses $O(1+\log_2 N_f)$ bits. Proposition~\ref{proposition:frequencies} bounds the total number of interval sums for one node by $\SM Y^4$, including all the auxiliary choices.

After the two reductions the quantities $\log_2 N_f$, $\log_2 B_*$, $\log_2 W_f$ and the precision requests are polynomial in $n$. In particular the large lifted modulus is never used as a precision request. For example, if each table factor is rounded on a grid with $q_1$ fractional bits and each interval sum has $q_2$ fractional bits, one may accumulate their products exactly using
\[
 hq_1+q_2+
 \left\lceil\log_2\!\big(N_f(1+B_*)(1+W_f)\big)\right\rceil+4
\]
bits per real component, with the errors specified in Section~\ref{sec:arithmetic}. The bound uses the sum of absolute magnitudes, so cancellation incurs no additional word length. The transform of $f$ adds only polynomially many bits.

\head{Intervals and Gaussian calls}
There are at most $d$ intervals and $\log_2(2L)=O(X_n)$. Theorem~\ref{theorem:windows} gives the operation count per tuple
\begin{equation}\label{eq:onewindow}
    2^{O(\sqrt n+d\log\log(n+4))}(1+X_n)^d n^{O(1)}
        \le \SM n^{d/2},
\end{equation}
since $d\log\log(n+4)=O(\sqrt n)$. The scale groups in \eqref{eq:scales} are again generated from mixed-radix counters. Their number can be large, but its logarithm is $O(X_n)$. The common rational denominators of Section~\ref{sec:windows} have polynomial bit length, as do the numerators of partial sums. In particular the absolute mass in \eqref{eq:shortbox} before its outer factors is at most $2^b(2JP')^d$. Each short-box path is processed separately.

The dimension of the unrestricted Gaussian is $O(\sqrt n+d\log\log(n+4))=O(\sqrt n)$. Its precision and input length are polynomial in $n$. In Appendix~\ref{app:gaussian}, select the largest approximate real diagonal entry and apply the zero test. When recursion is needed, form the selected column sum and release its lattice tables before making the single recursive call. The column sum, the chosen index and the remaining data in a suspended frame use polynomially many bits. The depth is polynomial. Only one set of closest-vector lists and two adjacent doubling tables need to be active. Their combined length is at most $\SM$.

Thus the live storage consists of the copied input, the outer arithmetic data, one set of counters and accumulators for the enclosing loops, and the workspace of one Gaussian call. These lengths add. The operation counts multiply over loops, giving the asserted bound from \eqref{eq:onewindow}.
\end{proof}

\subsection{A one-tape implementation}

\begin{lemma}[Local access on a single tape]\label{lem:locality}
Suppose the outer computation has $G$ short-record operations on at most $S$ live bits. It makes $N_0$ calls. Each call receives arguments by value and returns one short record. It uses at most $S_0$ live bits including the arguments and result, and has at most $L_0$ record operations. The space bounds include record headers, counters and saved control. Charge to $G$ the preparation and copying of each argument record and the transfer of each result. Let $R_0$ bound the length of a short record and assume $R_0\ge\lceil\log_2(2+S+S_0)\rceil$. The computation can be implemented on one two-sided tape in at most
\begin{equation}\label{eq:twozones}
 (1+R_0)^{O(1)}
 \left[(G+N_0+1)(1+S+S_0)+N_0(L_0+1)(1+S_0)\right]
\end{equation}
transitions, with the head at the origin upon entry to and exit from each call. The programs for the record operations are fixed and take polynomial time on short operands.
\end{lemma}

\begin{proof}
Use one alphabet with a fixed number of tracks. The origin has a permanent marker until final cleanup. The two occupied intervals grow in opposite directions.
\begin{center}
\small\sffamily
\setlength{\fboxsep}{5pt}
\color{ink}
\colorbox{accent!9}{\strut$\longleftarrow$\enspace Local data and work}
\colorbox{ink}{\strut\color{white}Origin}
\colorbox{ink!8}{\strut Stored arrays and saved control\enspace$\longrightarrow$}
\end{center}
Store records consecutively with self-delimiting indices and lengths, and maintain an end marker on each side. Include the record headers in the space counts. A bounded number of additional tracks carry a travelling counter and short buffers. To inspect the next data cell, shift the travelling information by one cell on these tracks. A sweep over the buffer, preserving a symbol in the control as needed, does this in polynomial time in its length. The buffer extends away from the origin. A positional counter needs $O(\log(2+S+S_0))=O(R_0)$ bits. In our application its length is polynomial in $n$. For a scan restricted to the left, the buffer and the end test also stay on the left.

Access to a bounded number of records takes a bounded number of scans. Insertion and deletion can move the intervening suffix by at most one short-record length, by copying backwards on extension and forwards on contraction. Reuse freed space and clear the old tail. These operations cost at most a polynomial in $1+R_0$ per cell traversed. Local arithmetic on short inputs can use a separate, reusable polynomial-size buffer growing away from the origin. Its cost is absorbed in the same polynomial factor. The extra buffer does not have to be traversed on every step of an arithmetic operation.

The outer program may traverse both intervals, and pays the first term of \eqref{eq:twozones}. Before a call, copy the arguments onto the left and put the head over the marker. All control information needed to resume the outer program stays on the right or in the finite control. During the call each instruction operates on a left-hand record or the marker. The fixed call program can use the marker as a reflecting endpoint. By induction on transitions, changing any cells strictly to the right leaves the complete local trajectory unchanged. No cell strictly to the right is written during the call.

On completion, locate the single result record, carry it in the short buffer to the marker, erase the temporary left interval on the other tracks and return the head to the marker. This needs at most a constant number of additional left scans up to the short-buffer factor. The second term of \eqref{eq:twozones} follows. Moving the result to its destination is an outer operation. In particular the number of local steps does not multiply the length of the right interval.
\end{proof}

\subsection{The resulting clock}

\begin{proof}[Proof of Theorem~\ref{theorem:search}]
The support in Proposition~\ref{proposition:gate} and isolation in Section~\ref{sec:search} give the order and the least solution or certify absence. Sections~\ref{sec:tate}--\ref{sec:lifting} reduce each query to finitely many node values. Section~\ref{sec:arithmetic} recovers them exactly, since the estimates in Section~\ref{sec:windows} and Appendix~\ref{app:gaussian} guarantee the rounding.

Use increasing order in the coordinate representations whenever a choice is required. If the prescribed shifts or distinct residues are unavailable, compute the answer by consecutive multiples until the first return. For the shifts there are $O(a)$ exclusions and the base has passed the small-order test. For the nodes the required number is $2^{o(n)}<q-1$ eventually. Thus the fallback affects only bounded input sizes. The machine can try the lists or test their sizes directly.

Apply Lemma~\ref{lem:locality} with the two calculations of Lemmas~\ref{lem:arrays} and~\ref{lem:nodework}. The interface in Lemma~\ref{lem:nodeinput} contains no references to right-hand data. The bounds are
\begin{equation}\label{eq:stagecosts}
 \begin{aligned}
 G&\le\SM Y^8, & S&\le\SM Y^2, & R_0&\le\SM,\\
 N_0&\le\SM Y^2, & L_0&\le\SM Y^4 n^{d/2}, & S_0&\le\SM .
 \end{aligned}
\end{equation}
For clarity, even a complete scan of both intervals for each short record copied across the origin costs a total of at most $\SM Y^4$ over all nodes. The preceding Horner evaluations cost at most $\SM Y^6$ transitions after the scan charge. Both allowances are already in the first term of \eqref{eq:twozones}. A short-record operation internal to a node costs only $\SM$ transitions. Together these give
\begin{equation}\label{eq:clockfinal}
       T\le\SM\big(Y^{10}+Y^6 n^{d/2}\big).
\end{equation}

The input is parsed on the original tape. Its length and the output length are $O(n)$. The final erasure, placement of the answer and return to the origin need only the outer scan allowance. Splitting write and move instructions costs a fixed factor. The integer bounds, counters and precision choices are generated by the program. Its control is independent of the input. The occupied length, including working buffers, is at most $\SM Y^2$ bits.

From \eqref{eq:parameters}, $\log_2Y=n/d+O(\sqrt n)$. To optimize the upper bound, consider integer dimensions with $d\sim\alpha\sqrt{n/\log_2 n}$ for a real parameter $\alpha>0$. Only the integer rule \eqref{eq:parameters} will be used by the machine. Then
\[
 \frac{\log_2Y}{X_n}\longrightarrow\frac1\alpha,\qquad
 \frac{d\log_2 n}{2X_n}\longrightarrow\frac\alpha2 .
\]
Since $\log_2\SM=o(X_n)$, taking the logarithm in \eqref{eq:clockfinal} gives
\[
 \limsup_{q\to\infty}\frac{\log_2 T}{X_n}
     \le\max\left\{\frac{10}{\alpha},\frac6\alpha+\frac\alpha2\right\}.
\]
For $\alpha=\sqrt{12}$ the second term is $\sqrt{12}$ and the first is strictly smaller. Finally $(\ln2)X_n\sim\scale$. To match the exact clock of Section~\ref{sec:formal}, write $T_q$ for the maximum number of transitions over valid inputs of field size $q$, using zero for an empty set. For $q\ge3$ use
\[
          t(q)=\max\{T_q,\lceil\exp(\sqrt{12}\,\scale)\rceil\}.
\]
Fill in the smaller arguments separately. The normalized logarithm of this upper bound tends to $\sqrt{12}$. The machine receives no clock as input.
\end{proof}

\head{Choice of parameter}
The excess of $6/\alpha+\alpha/2$ over $\sqrt{12}$ is $(\alpha-\sqrt{12})^2/(2\alpha)$. Thus $\sqrt{12}$ minimizes this upper bound. This calculation gives no lower bound for other implementations.

\head{Scope of verification}
The archived theorem in Section~\ref{sec:formal} proves an existential time constant. The sphere algorithm, lifting procedure, local evaluation schedule and estimates in \eqref{eq:stagecosts} are justified here by mathematical arguments. Two supplementary Lean calculations check the invariance of a given confined tape run under changes outside its interval and the clock calculation under stated cost bounds. They take confinement and cost bounds as hypotheses. The explicit constant for this algorithm has no end-to-end formal verification.

\head{Provenance}
Kaiyi Zhang set the research objective. OpenAI Codex contributed substantially to the design, derivations, formalization, finite tests and writing. The manuscript is primarily AI-generated. As of this version, no part of the work has been both checked and understood by a human.

%% file: gaussian.tex
\section{A normalized algorithm for lattice Gaussian sums}\label{app:gaussian}

\begin{theorem}\label{theorem:gaussian}
Let $A$ be rational symmetric positive definite of size $s$, $a\in\Q^s$, and $Q$ a rational polynomial of degree at most two. For data of total bit length $N$ the sum
\[
          \sum_{z\in\Z^s}\exp(-\pi\|z-a\|_A^2)\ee(Q(z)),
           \qquad \|x\|_A^2=x^tAx,
\]
can be approximated with complex absolute error $2^{-P}$ in deterministic bit time and space $2^{O(s)}(N+P)^{O(1)}$. The polynomial exponent is independent of $s$.
\end{theorem}

For comparison, Elkies and Kieffer~\cite[Theorem~1.4]{elkieskieffer} evaluate Riemann theta functions at reduced arguments in quasi-linear time in the precision, with a dimension factor $2^{O(s\log^2 s)}$. Here $s$ grows with the input. We need a $2^{O(s)}$ factor and can afford polynomial dependence on the precision.

Completing the square allows any rational Gaussian exponent with positive definite quadratic part and real minimum at least $-b$, with $N+P+b$ in place of $N+P$. The outside factor has modulus at most $2^{5b}$ and the centered mass has a bound as in \eqref{eq:mass}. If the completed minimum is $-t$ with $0\le t\le b$, one can compute $e^{\pi t}$ to error $2^{-l}$ by inverting $e^{-\pi t}$ computed to error $2^{-l-10\lceil b\rceil-4}$, since the latter exponential is at least $2^{-5\lceil b\rceil}$. If the centered mass is at most $2^u$, evaluating the centered sum and the outside factor to $P+5\lceil b\rceil+u+4$ fractional bits suffices. The estimates below use absolute errors throughout. Dimension zero is direct.

\subsection{Linear phases and half translates}

First consider
\begin{equation}\label{eq:lattice}
 \cT(G,F,c,\xi)=\sum_{x\in F\Z^r+c}
             \exp(-\pi\|x\|_G^2)\ee(\xi^t x)
\end{equation}
for a rational nonsingular $F$, rational symmetric positive definite $G$ and rational $c,\xi$. Write $L$ for their total bit length. For $h\in\{0,c\}$, $a\in\{0,1\}^r$, put
\[
 \Lambda=F\Z^r,\qquad \cS_{h,a}=\Lambda+h+Fa/2,\qquad
 d_{h,a}=\min_{x\in\cS_{h,a}}\|x\|_G^2 .
\]
For $\tau\ge1$ define $M_\tau(h,a)$ to be the sum over this translate of $\exp(-\pi\tau(\|x\|_G^2-d_{h,a}))$, and $Z_\tau(h,a)$ the same sum with the phase $\ee(\xi^t x)$. We have $M_\tau\ge1$, $|Z_\tau|\le M_\tau$. The target is $e^{-\pi d_{c,0}}Z_1(c,0)$. The subtractions in the exponent are exact rational subtractions.

On a pair $x,y\in\cS_{h,a}$ use $u=(x+y)/2$, $v=(x-y)/2$. The two integer coefficient vectors have sum and difference of the same parity $b$. Thus the image is the disjoint union of $\cS_{h,a\oplus b}\times\cS_{0,b}$ over $b\in\{0,1\}^r$, using bitwise addition modulo two. The inverse is $(u+v,u-v)$. Substituting closest points in these two translates proves $d_{h,a\oplus b}+d_{0,b}\ge d_{h,a}$ by the parallelogram identity. Hence
\begin{align}
 w_b&=\exp(-2\pi\tau(d_{h,a\oplus b}+d_{0,b}-d_{h,a}))\le1,\notag\\
 M_\tau(h,a)^2
   &=\sum_b w_b M_{2\tau}(h,a\oplus b)M_{2\tau}(0,b),\label{eq:double}\\
 M_\tau(h,a)Z_\tau(h,a)
   &=\sum_b w_b Z_{2\tau}(h,a\oplus b)Z_{2\tau}(0,b).\notag
\end{align}
For the last line put a phase only on $x=u+v$. Every level uses the same frequency. The real square root and subsequent division have denominators controlled by $M_\tau\ge1$, regardless of complex cancellation.

Take the products $q_0,g_0$ of the positive denominators of $F/2,c$ and $G$ respectively. Put $R=g_0 q_0^2$. The squared norms belong to $R^{-1}\Z$. In a shell of excess $k/R$, two points with the same lattice coefficients modulo $2(k+1)$ have a midpoint in the translate. The distance squared is then at most $4k/R$ by the parallelogram identity. If they differ, their difference is $2(k+1)Fz$ with $z\ne0$, so its squared norm is at least $4(k+1)^2/R$, a contradiction. The shell count is therefore at most $[2(k+1)]^r$. For $k=0$ this gives at most one global minimizer per coefficient parity. Compute a closest point in each $h+Fa/2+Fb+2\Lambda$ and retain those with the globally smallest squared distance. This finds all ties exactly. We detail the preprocessing cost below.

Let $U=2^u$ be the least power of two strictly larger than $2^r r!(1+R)^{r+1}$. Since $(1+k)^r\le r!\binom{k+r}r$ and $(1-e^{-\pi/R})^{-1}\le1+R$, we have $M_\tau<U$ for all $\tau\ge1$. For $\tau=2^J$ the contribution of all nonminimal terms to either table is bounded by
\begin{equation}\label{eq:toperror}
                    U\exp(-\pi(2^J-1)/R).
\end{equation}
Both $\log_2 R$ and $u$ are polynomial in $L$.

\subsection{Closest vectors, including preprocessing}

We give the details for a rational metric so that a change to real coordinates costs no precision. The approach uses Voronoi cells as in Micciancio and Voulgaris~\cite{mv}. After scaling by $q_0$ all inputs to a closest-vector query are integral, with integral positive definite inner product matrix $D=g_0G$. Use this metric in the current subsection.

For a lattice $L_0$ keep one shortest vector in each nonzero class of $L_0/2L_0$ and its negative. Denote this list by $\cA$. It suffices to check the inequalities $2\langle x,v\rangle\le\|v\|^2$ for $v\in\cA$ to test membership in the closed Voronoi cell $\mathcal V$ of zero, even in a larger ambient space. For any omitted $w\ne0$ choose its class representative $v$, taking zero for the zero class. Then $(w+v)/2,(w-v)/2$ are two nonzero lattice vectors summing to $w$ with sum of squared norms at most $\|w\|^2$. Add their inequalities and use induction on integral squared norms.

To find a shortest vector of $x+L_0$ compute
$\rho=\max_{v\in\cA} 2\langle x,v\rangle/\|v\|^2$.
Rank zero needs no query. Stop if $\rho\le1$. Else subtract an attaining $v$. The squared norm decreases. Put $y=x/\rho$. Then $y\in\mathcal V$ and $\|y-v\|=\|y\|$, so $y-v\in\mathcal V$. By convexity $(x-v)/\rho\in\mathcal V$. Thus from $2\mathcal V$ this procedure stays in $2\mathcal V$. In that set a fixed coset contains at most $3^{\operatorname{rank} L_0}$ points. Two points differing by $3w$ give $3\|w\|^2\le2\|w\|^2$ from the two inequalities for $w,-w$, so reduction modulo $3L_0$ on the coset is injective. For an arbitrary target take the least nonnegative $j$ with $2^j\ge2\|x\|+1$. Then $x\in2^j\mathcal V$ since every nonzero lattice vector has norm at least one. Descend successively for $2^{j-1}L_0,\ldots,L_0$ by scaling the same list. Each stage starts in twice its cell.

For construction apply LLL with parameter $3/4$~\cite[Proposition 1.26 and Remark 1.38]{lll} once to the integral basis in the $D$ metric. Use full backward size reduction in increasing column order before checking for an exchange, and restart after each exchange. Denote the columns by $b_i$, their orthogonalized lengths by $h_i$ and the prefix lattices by $L_i$. We have $h_{i+1}^2\ge h_i^2/2$. For any specified parity pattern in $L_i$, back substitution rounding to the nearest permitted integer gives squared norm at most $\sum_{j\le i}h_j^2\le(2^i-1)h_i^2$. The last coefficient $k$ alone contributes $k^2h_i^2$. Enumerate $|k|\le\sqrt{2^i-1}$ of the required parity. For each $k$ query the scaled list for $2L_{i-1}$ at $kb_i+\sum_{j<i}\epsilon_j b_j$, where $\epsilon$ is the parity pattern. Keep a shortest result. Building each prefix list once costs $2^{O(r)}$ queries in all.

For the bit bound let $D_{\rm init}$ denote the initial product of the prefix Gram determinants. Size reduction preserves this product and each exchange multiplies it by at most $3/4$. It is a positive integer with initial bit length polynomial by minor bounds. Each prefix determinant is between $1$ and $D_{\rm init}$. Thus $1/D_{\rm init}\le h_i^2\le D_{\rm init}$. After full reduction the column lengths are at most $\sqrt{rD_{\rm init}}$. At the next pass their initial lengths are bounded by the larger $C$ of this quantity and the largest original length. Before reducing a column its projection coefficients have absolute value at most $C\sqrt{D_{\rm init}}$. The subtracted multiples satisfy
\[
 |z_i|\le C\sqrt{D_{\rm init}}+1+\frac12\sum_{j>i}|z_j|
          \le(C\sqrt{D_{\rm init}}+1)(3/2)^r .
\]
This adds only polynomially many bits to the intermediate column norms. Since $\|x\|_2^2\le\|D^{-1}\|_\infty\|x\|^2$ with polynomial bit length of the inverse, the coordinates have polynomial bit length as well. Recompute projections by rational elimination using Gram minors.

The enumerated $k$ has $O(r)$ bits. The powers $2^j$ used for the scaled lattices can have polynomially many bits in the input length. The nonincreasing residual lengths keep all coordinates within polynomial bit length. A query uses at most $3^r$ strict descents per scale and at most $2^{r+1}$ list entries per scan. For the prefix lists the number of targets is bounded by $\sum_{i=1}^r 2^i(2\lfloor\sqrt{2^i-1}\rfloor+1)$, and the half translates require at most $2^{2r+1}$ parity queries. Even with sequential scans the overall time and space are $2^{O(r)}L^{O(1)}$.

\subsection{Absolute precision in doubling}

For target $2^{-t}$ in \eqref{eq:lattice} let
\begin{align*}
 v&=r+3u+12,& B_0&=1+R(t+u+5v+16),\\
 J&=\max(6,2\lceil\log_2 B_0\rceil),&
 p_0&=t+(J+5)v,\qquad \eta=2^{-p_0}.
\end{align*}
Since $1+J\le2^{J/2}$ we have $2^J\ge B_0(1+J)\ge1+R(p_0+u+16)$. Thus \eqref{eq:toperror} is less than $\eta/16$. Initialize the real table by the number of closest points and the complex one by their phase sum, rounding each phase on a common dyadic grid to absolute error at most $2^{-p_0-r-6}$. Rounding the latter sum to $p_0$ fractional bits per component adds at most $\eta/\sqrt2$, giving initial error below $\eta$.

For clarity, reduce rational phases modulo one first. For $e^{-\pi z}$, $z\ge0$, return zero at precision $2^{-l}$ if $z\ge l$. Otherwise compute $\pi$ by Machin's formula and arctangent series with $\lceil\log_2(2+l)\rceil+8$ extra bits. On the nonpositive real or imaginary axis the exponential has derivative of modulus at most one. At an approximate argument $w$ on the same axis the Taylor error through degree $j-1$ is at most $|w|^j/j!$, so $j\ge\max(2\exp(1)|w|,l+8)$ suffices. All rational arithmetic costs a polynomial in precision and bit length.

Suppose child entries have absolute error at most $E\in[\eta,1]$. Compute the weights of \eqref{eq:double} with error at most $\eta$, rounded to the same $p_0$ fractional bits and clipped to $[0,1]$. Accumulate exactly at denominator $2^{3p_0}$. The error per product is at most $(3U+U^2)E\le4U^2 E$. Each right side therefore has error at most $4\cdot2^r U^2 E$. The first approximate sum is nonnegative, and taking its square root cannot increase this bound because the true root is at least one. Round by integer square root within $\eta$ and clip to $[1,U]$. Division in the second line by that approximate root, then rounding to complex error at most $\eta$, gives
\[
 |\widehat Z-Z|\le4\cdot2^rU^2 E+U|\widehat M-M|+\eta
                         \le10\cdot2^r U^3 E\le2^v E .
\]
This also bounds the real error. Inductively the final error is at most $2^{Jv}\eta=2^{-t-5v}$. Restore the factor $e^{-\pi d_{c,0}}$ within $\eta$ and round to $t+2$ fractional bits in each component for error below $2^{-t}$. The two adjacent tables and distance table cost $2^{O(r)}(L+t)^{O(1)}$ bits. As $J$ and $p_0$ are polynomial, the same bound holds for time even with sequential scans.

\subsection{Quadratic phases by a single recursive call per level}

We prove Theorem~\ref{theorem:gaussian}. At a stage with target $\delta=2^{-m}$ write $A,a,Q$ for the current data, initially $m=P$. Let $A_0$ be the starting matrix. Take the least nonnegative $h$ with $2^h\ge\|A_0^{-1}\|_\infty$, computed by rational elimination. At depth $k$ the matrix will be $4^k A_0\succeq\mu_k I$, $\mu_k=2^{2k-h}$.

\head{Stopping rule}
If $\mu_k\ge64(s+m+1)^2$, keep only the vector $z_*$ obtained by rounding each coordinate of $a$ to a nearest integer, breaking ties deterministically. Every other vector has some coordinate at distance at least $1/2$ from its center. Keeping half of the real exponent for summation bounds the omitted mass by
\[
 e^{-8\pi(s+m+1)^2}(1+\sqrt{2/\mu_k})^s<2^{-m-6}.
\]
Here the one-dimensional translated Gaussian estimate follows by integrating its superlevel counts, bounded by length plus one. The remaining term can be evaluated directly to error below $2^{-m-2}$. No nearest-vector assertion in the $A$ metric is required for $z_*$.

\head{Choosing a single child}
Otherwise split $z=2x+\epsilon$, $\epsilon\in\{0,1\}^s$, and denote its child sums by $A_\epsilon$. Their centers are $a_\epsilon=(a-\epsilon)/2$, their matrices $4A$ and their phases
$Q(2x+\epsilon)=4x^t C x+b_\epsilon^t x+c_\epsilon$,
with $C=C^t$ the quadratic part of $Q$. Let
\[
 J_0=2^s,\qquad G_{\epsilon\eta}=A_\epsilon\overline{A_\eta},\qquad
 \tau=\delta/(16J_0),\qquad p_G=2m+2s+10.
\]
We show below how to compute entries of this Gram matrix to error $2^{-p_G}=\tau^2/4$ without recursion. Choose an index $*$ of largest approximate real diagonal entry. If that entry is at most $4\tau^2$, all $|A_\epsilon|<3\tau$ and returning zero is sufficient. Otherwise $|A_*|^2>15\tau^2/4$ and $|A_\epsilon|^2\le|A_*|^2+\tau^2/2$. In particular $|A_\epsilon|\le2|A_*|$.

Recurse only on $A_*$, requesting error $\tau/4=2^{-m-s-6}$. Then
\[
 \left|\frac{\widehat G_{\epsilon *}}{\overline{\widehat A_*}}-A_\epsilon\right|
 \le \frac{\tau^2/4+2|A_*|\tau/4}{|A_*|-\tau/4}\le\tau .
\]
Sum the selected column of dyadics exactly and divide by $\overline{\widehat A_*}$. With rounding error $\delta/4$ the total error is at most $J_0\tau+\delta/4<\delta$. Only the diagonal and one column are needed.

\head{Gram entries without recursion}
In the product of two children use $u=x+y$, $v=x-y$. The parity restriction $u\equiv v\bmod2$ is the average of $\ee(\rho^t(u-v)/2)$ over $\rho\in\{0,1\}^s$. Set
\begin{align*}
 B&=2A,& a'&=a_\epsilon+a_\eta,& b'&=a_\epsilon-a_\eta,\\
 D&=4C,& f&=(b_\epsilon-b_\eta+\rho)/2,& g&=(b_\epsilon+b_\eta-\rho)/2 .
\end{align*}
With $c'=c_\epsilon-c_\eta$, the Gram entry is the average of the sums
\[
 \sum_{u,v\in\Z^s}
 e^{-\pi(\|u-a'\|_B^2+\|v-b'\|_B^2)}
         \ee(u^t D v+f^t u+g^t v+c').
\]
Poisson summation in $v$~\cite[pp.~2--4]{elkies} with Fourier kernel $\ee(-x^t y)$ yields frequencies $\nu=k-D^tu-g$, $k\in\Z^s$, real factor $(\det B)^{-1/2}e^{-\pi\|\nu\|_{B^{-1}}^2}$ and additional phase $-b'^t\nu$. This is the Fourier transform of the translated Gaussian. For fixed $u$ the function of $v$ is a Schwartz function. The transformed sum converges absolutely because the triangular change in the next display is invertible and the real form is positive definite. Use rational data
\[
 G=\begin{pmatrix}B&0\\0&B^{-1}\end{pmatrix},\quad
 F=\begin{pmatrix}I&0\\-D^t&I\end{pmatrix},\quad
 c=\binom{-a'}{-g},\quad \xi=\binom{f}{-b'} .
\]
The sum equals $D_0\cT(G,F,c,\xi)$ from \eqref{eq:lattice} in rank $2s$, with $D_0=\ee(c'+f^t a')(\det B)^{-1/2}$. If $V=s(h+1)$, then $|D_0|\le2^V$. Use the bound $|\cT|\le2^u$ computed for this call. Compute both factors to absolute error $2^{-l}$ with $l=p_G+u+V+12$. For $D_0$ use $l+V+4$ bits for the phase and approximate the square root of $1/\det B$ by scaled integer square root to $l+4$ bits. Their product error is below $2^{-p_G-6}$. Round the components to $p_G+4$ fractional bits. Averaging the dyadics over $\rho$ preserves the required accuracy.

\head{Depth and bit length}
At depth $k$ the precision request is $m=P+(s+6)k$. Put $H_0=N+h+P+s+8$. At $k=4H_0$ we have $\mu_k\ge2^{7H_0}$ and $s+m+1\le5H_0^2$, so the stopping rule has already applied. Minor bounds give $h=N^{O(1)}$. Along the chosen path the starting variable is $2^k x+d_k$ with $0\le d_{k,i}<2^k$. Reconstruct all centers and polynomials directly from this substitution. Their bit lengths are polynomial in $N+P$. Magnitudes of child sums are at most $(1+2^{h/2})^s$. Thus all Gram data, target precisions and rational arithmetic have polynomial bit lengths.

Each level uses at most $2J_0$ Gram entries, each averaging $J_0$ linear-phase calls of rank $2s$. There is only one recursive child per level and the depth is polynomial. The time and space of the linear-phase routine therefore give the bounds of Theorem~\ref{theorem:gaussian}.\hfill$\square$

%% file: references.tex
\Needspace{7\baselineskip}
\phantomsection

%% file: main.bbl
\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{3.5pt}
\fontsize{10pt}{12pt}\selectfont
\bibitem{akshima} Akshima, R. Bacho, Y.-H. Huang, E. Kiltz, A. Nishaburi,
S. Nooripoor, N. Tittelbach and E. Wiedijk.
\href{https://opencryptology.org/2026/3187.pdf\#page=12}{A subexponential time algorithm for elliptic curve discrete logarithm}.
Cryptology ePrint Archive, 2026/3187, Corollary 2.
\bibitem{diem} C. Diem.
\href{https://doi.org/10.2140/ant.2013.7.1281}{On the discrete logarithm problem in elliptic curves II}.
Algebra \& Number Theory \textbf{7} (2013), 1281--1323, Theorem~2.
\bibitem{elkies} N. D. Elkies.
\href{https://people.math.harvard.edu/~elkies/M272.19/sep16.pdf\#page=2}{Introduction to theta functions of lattices}.
Math 272y, Harvard University, 16 September 2019, pp.~2--4.
\bibitem{elkieskieffer} N. D. Elkies and J. Kieffer.
\href{https://arxiv.org/pdf/2505.22382v2\#page=3}{Fast evaluation of Riemann theta functions in any dimension}.
arXiv:2505.22382v2 (2025), Theorem~1.4.
\bibitem{kaarelson} K. Kaarelson.
\href{https://github.com/kaarelkaarelson/fast-ecdlp/blob/main/v2/paper.pdf}{A fast algorithm for elliptic-curve discrete logarithms}.
Preprint, version 2, 1 November 2026, Theorem~1. \href{https://github.com/kaarelkaarelson/fast-ecdlp}{Source and supplementary material}.
\bibitem{lauter} K. E. Lauter and K. E. Stange.
\href{https://arxiv.org/pdf/0803.0728\#page=2}{The elliptic curve discrete logarithm problem and equivalent hard problems for elliptic divisibility sequences}.
arXiv:0803.0728v2 (2008), Theorem~1.
\bibitem{lll} A. K. Lenstra, H. W. Lenstra Jr. and L. Lov\'asz.
\href{https://doi.org/10.1007/BF01457454}{Factoring polynomials with rational coefficients}.
Mathematische Annalen \textbf{261} (1982), 515--534. See also the \href{https://pub.math.leidenuniv.nl/~lenstrahw/PUBLICATIONS/1982f/art.pdf\#page=8}{rational inner product case}.
\bibitem{lzr} S. Liu, B. Zhang and K. Ren.
\href{https://opencryptology.org/2026/3020.pdf\#page=4}{A deterministic subexponential-time algorithm for the discrete logarithm problem}.
Cryptology ePrint Archive, 2026/3020, Theorem 1.1.
\bibitem{tate} L. Meier and V. Ozornova.
\href{https://arxiv.org/pdf/1812.04425\#page=55}{Rings of modular forms and a splitting of $\mathrm{TMF}_0(7)$}.
Appendix A.3, Theorem A.16. See also J. H. Silverman,
\emph{Advanced Topics in the Arithmetic of Elliptic Curves}, Springer, 1994, Theorem V.1.1.
\bibitem{mv} D. Micciancio and P. Voulgaris.
\href{https://doi.org/10.1137/100811970}{A deterministic single exponential time algorithm for most lattice problems based on Voronoi cell computations}.
SIAM Journal on Computing \textbf{42} (2013), 1364--1391. See also the \href{https://cseweb.ucsd.edu/~daniele/papers/Voronoi.pdf}{extended abstract}, Corollary 3.3.
\bibitem{miller} V. S. Miller.
\href{https://doi.org/10.1007/s00145-004-0315-8}{The Weil pairing, and its efficient calculation}.
Journal of Cryptology \textbf{17} (2004), 235--261, \href{https://link.springer.com/content/pdf/10.1007/s00145-004-0315-8.pdf\#page=7}{Algorithm~1}.
\bibitem{jacobi} NIST Digital Library of Mathematical Functions.
\href{https://dlmf.nist.gov/20.5\#E9}{Jacobi's triple product, \S20.5, equation (20.5.9)}.
\bibitem{onishi} Y. \^{O}nishi.
\href{https://doi.org/10.1017/S0013091503000695}{Determinant expressions for hyperelliptic functions}.
Proceedings of the Edinburgh Mathematical Society \textbf{48} (2005), 705--742. See \href{https://arxiv.org/pdf/math/0105189}{equation~(0.1) in the preprint}.
\bibitem{pila} J. Pila.
\href{https://arxiv.org/pdf/math/0504570\#page=5}{Counting points on curves over families in polynomial time}.
arXiv:math/0504570, Theorem F.
\bibitem{pohlig} S. C. Pohlig and M. E. Hellman.
\href{https://doi.org/10.1109/TIT.1978.1055817}{An improved algorithm for computing logarithms over $\mathrm{GF}(p)$ and its cryptographic significance}.
IEEE Transactions on Information Theory \textbf{24} (1978), 106--110, \href{https://ee.stanford.edu/~hellman/publications/28.pdf\#page=3}{Section~IV}.
\bibitem{saroha} A. Saroha.
\href{https://opencryptology.org/2026/3145.pdf}{The deterministic discrete-logarithm algorithm of Liu, Zhang and Ren is slower than exhaustive search below $2^{2^{2^{524279}}}$: a parameter fix, and an extension to every elliptic curve}.
Cryptology ePrint Archive, 2026/3145.
\bibitem{schoof} R. Schoof.
\href{https://www.numdam.org/item/JTNB_1995__7_1_219_0/}{Counting points on elliptic curves over finite fields}.
Journal de Th\'eorie des Nombres de Bordeaux \textbf{7} (1995), 219--254.
\bibitem{semaev} I. A. Semaev.
\href{https://doi.org/10.1090/S0025-5718-98-00887-4}{Evaluation of discrete logarithms in a group of $p$-torsion points of an elliptic curve in characteristic $p$}.
Mathematics of Computation \textbf{67} (1998), 353--356.
\bibitem{semaevbinary} I. Semaev.
\href{https://arxiv.org/abs/1504.01175}{New algorithm for the discrete logarithm problem on elliptic curves}.
arXiv:1504.01175 (2015).
\bibitem{shoup} V. Shoup.
\href{https://www.shoup.net/papers/dlbounds1.pdf}{Lower bounds for discrete logarithms and related problems}.
EUROCRYPT 1997, pp.~256--266, Theorem~1.
\bibitem{silverman} J. H. Silverman.
\href{https://doi.org/10.1007/978-0-387-09494-6}{The Arithmetic of Elliptic Curves}.
2nd ed., Springer, 2009, Chapters III and XI.
\bibitem{stange} K. E. Stange.
\href{https://arxiv.org/pdf/0710.1316\#page=21}{Elliptic nets and elliptic curves}.
Algebra \& Number Theory \textbf{5} (2011), 197--229, especially Lemma 4.2 and Proposition 4.3.
\bibitem{stein} W. A. Stein.
\href{https://wstein.org/books/modform/stein-modform.pdf\#page=31}{Modular Forms, a Computational Approach}.
American Mathematical Society, 2007, Theorem 2.11.
\bibitem{stromberg} F. Str\"omberg.
\href{https://doi.org/10.1007/s00209-013-1145-x}{Weil representations associated with finite quadratic modules}.
Mathematische Zeitschrift \textbf{275} (2013), 509--527. See \href{https://arxiv.org/pdf/1108.0202\#page=12}{Definition~5.1 in the preprint}.
\bibitem{zhang} K. Zhang.
\href{https://github.com/kzoacn/math/tree/dlog-v2.2/preprints/Deterministic-discrete-logarithms-in-finite-fields-via-lattice-Gaussian-sums-December-13-2026}{Deterministic discrete logarithms in finite fields via lattice Gaussian sums}.
Preprint v2.2, 13 December 2026. \href{https://hexagonmath.org/2612.01628v1}{Hexagon 2612.01628v1}.
\bibitem{earlier} K. Zhang.
\href{https://github.com/kzoacn/math/tree/c2c6968e5acc5d9d74a7b25863c8f4e8d6e1413d/preprints/A-deterministic-subexponential-algorithm-for-elliptic-curve-discrete-logarithms-December-15-2026}{A deterministic subexponential algorithm for elliptic curve discrete logarithms}.
Preprint, 15 December 2026.
\bibitem{verified} K. Zhang.
\href{https://github.com/kzoacn/math/releases/tag/ec-dlog-lean-v1}{A machine-checked subexponential algorithm for elliptic curve discrete logarithms}.
Preprint, 16 December 2026. Lean sources and proof exports, release \code{ec-dlog-lean-v1}.
\end{thebibliography}
